\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={How Good Are Weighted Means?},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\T}{^{\!\top}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\MM}{\mathcal M}
\newcommand{\norm}[1]{\lVert #1\rVert}
\setlist{itemsep=1pt,topsep=3pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.7ex \@plus -.8ex \@minus -.2ex}{1.5ex \@plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.6ex \@plus .6ex \@minus -.2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}}
\title{\vspace{-3em}How Good Are Weighted Means?}
\author{Ryan Saklad}
\date{December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
\noindent
A known random design reveals some entries of a bounded population.
How much accuracy can an estimator gain by choosing how to combine
the entries \emph{after} seeing their values?
For real numbers in $[-1,1]$, weights chosen from the design alone
can attain worst mean squared error within $\pi/2$ of any method.
No smaller constant works, even for the ordinary population mean.
This answers a question of Chen, Valiant and Valiant.
For $k$-dimensional entries of norm at most one, observed as whole
vectors, the sharp factor is
$k/(\E\norm{G})^2$, where $G$ is standard Gaussian in $\mathbb R^k$.
One set of scalar weights works in every dimension.
The factor is $4/\pi$ in the plane and tends to one as $k$ grows.
One sequence of sampling designs forces these constants even against
affine rules with matrix weights.
The comparisons extend to independent outcomes with bounded second
moments. We also treat several simultaneous linear targets,
positive semidefinite quadratic losses and complex observations.

\end{abstract}

\section{What is gained by seeing the values?}\label{sec:intro}

A sampling plan can depend on the names and groups of the units
being measured. Once the sample has been selected, there are two
opportunities to use that information. One can set a weight for
each selected unit before observing any values. Or one can wait
and use what the values reveal about each other. For instance,
three measurements on the same side of zero may call for less
shrinkage than three that disagree.

We compare the best of these two strategies in worst-case mean
squared error. The distinction matters even for three independent
coin tosses.

\paragraph{Three pairs.} A test has two questions on each of three
topics. Independent fair coins pick one question per topic. On each
picked question we get $k\ge1$ independent answers, scored $1$ for a
correct answer and $-1$ otherwise. The score of a question is its
expected outcome. We want the mean of all six scores. Our error is the
mean squared error over the coins and answers, maximized over the six
unknown scores in $[-1,1]$.

For exact readings this is a small instance of the assignment
problem studied in~\cite{hull2026,sudijono2026}. We give the
conversion in Section~\ref{sec:related}.

The plain average of the outcomes has worst error $1/3$. If in each
pair one question is always answered correctly and the other always
incorrectly, the mean is zero and the average is the mean of three
independent signs. Multiplying the average by
$\sqrt3/(1+\sqrt3)\approx0.634$ reduces the worst error to
$1/(1+\sqrt3)^2\approx0.1340$ for every $k$. No weights do better.

Now suppose we observe the three picked scores $y_1,y_2,y_3$ exactly.
The rule
\[
 \frac{9-\sqrt{17}}{24}(y_1+y_2+y_3)
       +\frac{5-\sqrt{17}}{24}y_1y_2y_3
\]
attains the smallest possible worst error for these observations,
$(21-4\sqrt{17})/36\approx0.1252$. At $(1,1,1)$ the nonlinear and
linear predictions are $0.646$ and $0.634$. At $(1,1,-1)$ they are
$0.167$ and $0.211$. The gap in worst error is a factor of about
$1.07$ (Appendix~\ref{app:more}).

\paragraph{The question.}
Chen, Valiant and Valiant \cite[after Fact~1 and Section~1.3]{chen2020}
reported a factor of $1.004$ and conjectured a universal constant for
the ratio of the best linear risk to the best unrestricted risk.
Their samples and targets are jointly random, with an arbitrary known
law independent of the unknown values. Our answer is $\pi/2$.
The reduction in worst-case root mean squared error from allowing
nonlinear rules is therefore at most $1-\sqrt{2/\pi}$, about $20.2\%$.

\paragraph{Why the gap changes with dimension.}
A vector can enter this question in two ways. If several averages
of the same scalar entries are requested at once, a single hard
population must work for all of them. The factor remains $\pi/2$.
If instead each entry is itself a vector and all its components are
seen together, the factor for the mean decreases to one. In the
second problem a scalar multiplier is applied to an entire vector.
We allow the competing linear estimator to mix components freely
when proving sharpness.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}llcl@{}}
\toprule
One reading & Target and loss & Sharp factor & Result\\
\midrule
Real number & Scalar, squared error & $\pi/2$ & Theorems~\ref{thm:main}, \ref{thm:sharp}\\
Real number & Several targets, quadratic & $\pi/2$ & Theorem~\ref{thm:vector}\\
Complex number & Several targets, Hermitian & $4/\pi$ & Theorem~\ref{thm:complex}\\
Vector in $\mathbb R^k$ & Scalar coefficients, squared norm & $k/(\E\norm G)^2$ & Theorem~\ref{thm:balls}\\
\bottomrule
\end{tabular}
\caption{Smallest universal multipliers for worst mean squared error.
Here $G$ is standard Gaussian in $\mathbb R^k$. Each line covers both
exact measurements and independent readings subject to the second-moment
bounds of Section~\ref{sec:setting}.}\label{tab:summary}
\end{table}

We first prove the real comparison and exhibit designs on a Boolean
cube that force the factor $\pi/2$. Sections~\ref{sec:model}
and~\ref{sec:compute} discuss repeated measurements and how to
certify a set of weights. Section~\ref{sec:extensions} explains
the other entries of Table~\ref{tab:summary}. The key to the
lower bounds is to extract a Gaussian prediction error that no
method can predict from the sample. The sharp examples exploit
the difference between measuring a single large effect and measuring
many small ones.

\section{The setting}\label{sec:setting}

\paragraph{Numbers and draws.} There are $N$ unknown numbers $x=(x_1,\dots,x_N)$. A \emph{draw} is one of finitely many possible results of a chance mechanism, and its probability is known. It says which numbers we look at and which sum we want, namely $b\cdot x=\sum_jb_jx_j$ with known coefficients $b=(b_1,\dots,b_N)$. For the mean of all numbers, every $b_j$ is always $\frac1N$. The coefficients change with the draw if, for example, the mean of a second random group is wanted. We write $\E$ for the mean over all that is random. There are two cases.
\begin{itemize}
\item[(a)] \emph{The numbers are seen.} The draw shows $x_j$ for all $j$ in a set $A$.
\item[(b)] \emph{Only outcomes are seen.} The draw gives a list $j_1,\dots,j_L$, in which the same number may occur several times. For each entry of the list we see one random outcome. The outcomes of number $j$ have an unknown law $P_j$ with the mean $x_j$. Given the draw, all outcomes are independent.
\end{itemize}

\paragraph{Methods.} A method $Q$ reports an estimate of $b\cdot x$
using the draw and what it reveals. Its risk, also called its error,
is $\E(Q-b\cdot x)^2$. In case~(a) we can allow any function, since the
design is finite. In case~(b) take measurable rules, so the risk is
defined for every allowed set of laws, possibly as $+\infty$.
Independent randomization cannot reduce the risk since averaging
the estimate over that randomization can only improve it.
For a quadratic loss that ignores some directions, first project
onto its range. These reductions apply to competitors of finite risk.

A \emph{weighted mean} multiplies each reading by a fixed coefficient
and sums. The weights can depend arbitrarily on the draw. They can be
negative and their sum is unrestricted. The exact-reading class is the semilinear class
of \cite{chen2020}.

\paragraph{What is known.} Let $D\subseteq[0,\infty)^N$ be nonempty,
compact and convex. For exact readings the feasible populations are
\[
 K=\{x\in\mathbb R^N:(x_j^2)_j\in D\}.
\]
For outcomes we require $\E_{P_j}Y^2\le d_j$ simultaneously for some
$d\in D$. This second requirement already implies $x_j^2\le d_j$.
Neither experiment requires that every smaller nonnegative vector
belong to $D$. The same singleton $D=\{(1,\ldots,1)\}$ restricts
exact readings to signs but allows every tuple of outcome laws
with second moments at most one.
The worst error is the supremum over the corresponding populations
or laws. Boxes, bounds on sums of squares and intersections of these
are examples. Bounds with a known center are covered by translation
in Theorem~\ref{thm:vector}.

\paragraph{What is fixed.} The unknown population or tuple of laws
is fixed before the draw. In particular, the adversary cannot change
an unobserved number after learning which other numbers were seen.
We use random populations only to prove lower bounds.

\paragraph{The draw must not depend on the numbers.} Its probabilities
are the same for all populations or tuples of laws. A random number
generator can pick the questions of a test in advance. The assumption
can fail if the chance of a timeout depends on the unknown scores
or if earlier outcomes decide which question comes next. Then the
theorem can fail too. For example, reveal a sign if and only if it
is $+1$. An unrestricted rule recovers the sign exactly, since
seeing nothing identifies $-1$. On that draw a weighted mean gives
$0$ and is wrong by $1$.

\section{The theorem}\label{sec:theorem}

\begin{theorem}[Real comparison]\label{thm:main}
In both cases some weights have this property.
\begin{itemize}
\item[(a)] If the numbers are seen, every method $Q$ has an allowed $x$ at which its error is at least $\frac2\pi$ times the error of the weighted mean at every allowed $x'$.
\item[(b)] If only outcomes are seen, every method $Q$ has allowed laws $P_1,\dots,P_N$ at which its error is at least $\frac2\pi$ times the error of the weighted mean at all allowed laws $P_1',\dots,P_N'$. There are $a_1,\ldots,a_N$ with $(a_1^2,\dots,a_N^2)\in D$
such that each $P_j$ is supported on $\{-a_j,a_j\}$. Point masses
are allowed.
\end{itemize}
\end{theorem}

For mean squared error the largest possible proportional saving
over these weights is $1-2/\pi$, about $36.3\%$.

Case~(b) includes outcomes with known bounds. Suppose we know that all outcomes of $P_j$ lie between $-B_j$ and $B_j$. Let $D$ contain only the list $(B_1^2,\dots,B_N^2)$. Then all such laws are allowed, and the hard laws $P_j$ in~(b) are supported on $\{-B_j,B_j\}$. So they respect the bounds too.

\paragraph{Where $\pi/2$ comes from.} We compare everything with the prediction of random numbers. Suppose for a moment that the numbers are random with mean $0$, and that we know the matrix $M$ of their mean products $M_{ij}=\E\,x_ix_j$. This is their \emph{covariance matrix}. Then for each draw we can choose the weights that predict $b\cdot x$ from the numbers seen with the smallest mean squared error. We write $\res_M(A,b)$ for this smallest error. Let $V$ be the largest value of its mean $\E\res_M(A,b)$ over all covariance matrices with a diagonal in $D$. Let $F_{\min}$ be the infimum of the worst errors of all weighted means, and let $R_{\min}$ be the infimum for all methods. Appendix~\ref{app:numbers} shows that
\begin{equation}\label{eq:chain}
\tfrac2\pi V\ \le\ R_{\min}\ \le\ F_{\min}\ \le\ V.
\end{equation}

For the upper bound we choose weights that work simultaneously
for all feasible covariance matrices. For the lower bound take a centered
Gaussian population with a most adverse covariance $M$. The residual $h$
in each linear prediction is independent of the observed entries, so no
function of them can predict it. This would prove the lower bound with
constant one, except that the Gaussian population can violate the
constraints. Keep its signs and give the $j$th entry size $\sqrt{M_{jj}}$.
The observations still reveal nothing about $h$. The target retains
a correlation with $h$ proportional to
$\E[Z\operatorname{sign}Z]=\E|Z|=\sqrt{2/\pi}$ for a standard
normal $Z$. Squaring gives the factor $2/\pi$.

For the three pairs with exact scores the four numbers in~\eqref{eq:chain} are approximately $0.0853$, $0.1252$, $0.1340$ and $0.1340$. If only outcomes are seen, we add independent noise to the normal numbers that are seen. The rest of the proof stays the same (Appendix~\ref{app:noise}).

\section{No smaller factor is enough}\label{sec:sharp}

We outline the construction for the scalar problem. Appendix~\ref{app:sharp}
proves the bounds for this design. Appendix~\ref{app:balls-sharp}
treats the larger class in which outcomes have only a second-moment bound.

\begin{theorem}[Sharpness for the ordinary mean]\label{thm:sharp}
Let $c<\frac\pi2$.
\begin{itemize}
\item[(a)] There are an $N$, a chance mechanism and a method $Q$ with the following property. The draw shows some of $N$ numbers, and the mean of all $N$ is wanted. Every weighted mean has an $x$ with entries between $-1$ and $1$ at which its error is more than $c$ times the error of $Q$ at every such $x'$.
\item[(b)] The same is true for every $k\ge1$ if we see only $k$ outcomes between $-1$ and $1$ of each picked number.
\end{itemize}
\end{theorem}

\paragraph{The design.} A benchmark has one question for each combination $u$ of $r$ features. We write $u_i=1$ if the question has feature $i$, and $u_i=-1$ if not. So there are $N=2^r$ questions. The score of question $u$ is $x(u)$. The draw picks one of the $r$ features uniformly, say feature $i$. It shows the scores of all questions without this feature, and of $m$ questions drawn independently and uniformly with replacement from the other half. For the limiting comparison take $m=\lceil\sqrt r\,\rceil$.

The draw records the sampled indices with multiplicities. For the
set-valued design of~\cite{chen2020}, average the exact-reading rule
over draws conditional on the observed set. The target is fixed, so
Jensen's inequality preserves the risk bound at each population.
The lower bound for weights allows even the full draw.

Let $e_i$ be the mean of $x(u)u_i$ over all questions. We call it the \emph{effect} of feature $i$. It is half the difference between the mean score with this feature and the mean score without it. So
\begin{equation}\label{eq:effect}
\text{mean of all scores}\ =\ \text{mean of the half that is seen}\ +\ e_i.
\end{equation}

\paragraph{One large effect.}
Suppose $r=101$, $m=11$, and $x(u)=u_h$ for one unknown $h$.
The population mean is zero. The complete face has mean zero
unless $i=h$, in which case its mean is $-1$. Its risk is thus
$1/101$. Yet the exceptional draw is easy to recognize here.
The face values are all $-1$ and every sampled value on the
other side is $1$. A rule that estimates $e_i$ using the small
sample and shrinks that estimate towards zero can correct most of
this error. It must still work when the population has no dominant
feature.

\paragraph{Many small effects.}
Let $x(u)$ be the majority sign. By conditioning on the other
$100$ features, every effect is
$e=\binom{100}{50}/2^{100}\approx0.0796$.
The face mean alone has risk $e^2\approx0.00633$, or about
$0.640/101$. A sample of eleven values can occasionally trigger a
correction even here. The proof accounts for those events.

The first-level Fourier coefficients satisfy $\sum_i e_i^2\le1$
by orthogonality. A single feature attains one. When all individual
effects are small, the bound improves to $2/\pi+o(1)$.
We need a stronger fact. Even if a few effects are large, the sum of
squares after clipping each effect at the same small threshold obeys
the improved bound. This is what permits a single procedure to
handle both examples.

\paragraph{How large are the examples?}
For exact scores a threshold of $0.474$ and just ten samples on the
second face give a strict ratio above $1.001$ at $r=2500$
(Appendix~\ref{app:sharp}). We give a short proof of the required
Fourier bound of Ky and Dang~\cite{kydang2026}. These are
sufficient sizes. There are still $2^{2500}$ sites. The three-pair
example is much smaller.
How small can a design be for a given separation?

\section{Testing a language model}\label{sec:model}

Consider a fixed benchmark of $N$ questions. An answer earns a
score in $[-1,1]$, for example $1$ for right and $-1$ for wrong.
We want the mean of the $N$ expected scores. Draw a list of questions
using a known plan independent of the model, allowing repetitions, and
use independent random seeds for all answers. The input to an estimator
is the list and the scores. The model weights, token probabilities and
auxiliary attempts are unavailable.

\begin{corollary}[A fixed benchmark]\label{cor:model}
For each sampling plan there are weights independent of the model
whose risk at every model is at most $\pi/2$ times the worst risk
of any given competitor over independent right-or-wrong answers
with arbitrary success probabilities, one per question.
\end{corollary}

\begin{proof}
Let $P_j$ be the law of the outcome of one answer to question $j$. With fresh random numbers the outcomes are independent. They lie between $-1$ and $1$, so the laws are allowed if $D$ contains only the list $(1,\dots,1)$. Now use Theorem~\ref{thm:main}(b). The hard laws are supported on $\{-1,1\}$.
\end{proof}

The lower comparison uses all vectors of success probabilities.
It also applies, in the sense of a supremum, to a class realizing
every interior vector. To see this, restrict to a one-token test
with two possible scores and a different final prompt token for each
question. A decoder can use only the final token. Set its logit for
the right answer relative to a single wrong answer to the required
log odds. In the finite decoder construction a wider vocabulary is
accounted for by the total mass of the wrong tokens. At a fixed
benchmark size the risk of any rule on these binary records is
continuous in the success probabilities, since it is a finite sum.
Thus interior probabilities approximate endpoint witnesses. Every
strict separation in Theorem~\ref{thm:sharp}(b) survives this
approximation. This argument concerns realizability. It makes no
prediction about training or any particular deployed model.

\paragraph{One budget, two sampling plans.}
Draw $100$ of $1{,}000$ questions uniformly without replacement and
obtain four independent binary answers per question. On the percentage
scale the plain average has worst root mean squared error $4.75$
points to two decimal places. Shrinking toward $50\%$ by multiplying
the deviation by $0.913$ gives about $4.33$ points. A raw accuracy
of $80\%$ becomes $77.4\%$. This rule, with the unrounded coefficient
in Appendix~\ref{app:more}, is minimax even among nonlinear methods.
In fact no preassigned sampling plan with at most $100$ distinct
questions and $400$ answers \emph{in expectation} does better
(Theorem~\ref{thm:repeat-srs}).

The same worst risk holds for any number of answers per selected
question from two onward. In a least favorable population every
question has a deterministic answer. At the same budget of $400$
answers, testing $400$ distinct questions once each gives $2.50$
points for the plain average and about $2.38$ points for the minimax
rule. These are worst-case comparisons. The variance formula in
Appendix~\ref{app:more} also shows how repetition helps at an
individual model with variable answers \cite[Section~3.1]{miller2024}.

\section{How to find the weights}\label{sec:compute}

\paragraph{A guarantee for given weights.} Let $v_j$ be the weight of number $j$ in a draw minus the coefficient $b_j$. The weight is $0$ if the number is not seen, and in case~(b) we add up the weights of all its outcomes. Suppose we have found numbers $\lambda_1,\dots,\lambda_N$ with
\begin{equation}\label{eq:guarantee}
\E\,(v\cdot x)^2\ \le\ \lambda_1x_1^2+\dots+\lambda_Nx_N^2\qquad\text{for all $x$.}
\end{equation}
Every certificate bounds the worst error in case~(a) by
$\max_{d\in D}\lambda\cdot d$. For $D=[0,1]^N$ this is
$\sum_j\lambda_j$, since~\eqref{eq:guarantee} forces
$\lambda_j\ge0$. For case~(b) also require that $\lambda_j$
dominate the expected sum of squared weights assigned to outcomes
at site $j$. For the unit box even \emph{evaluating given weights}
to a factor strictly better than $\pi/2$ is NP-hard
\cite[Proposition~1]{chen2020}.

\paragraph{Optimizing the certificate.}
Omit any coordinate with $d_j=0$ throughout $D$.
Minimizing $\max_{d\in D}\lambda\cdot d$ over eligible weights
and certificates gives exactly $V$, including its analogue in
case~(b) (Theorem~\ref{thm:certificate}). This gives an upper bound
on the best linear risk and a comparison with all methods.

For $n$ draws form the $N\times n$ matrix $L$ with columns
$\sqrt{p_\omega}\,v_\omega$. By the Schur complement,
\eqref{eq:guarantee} is equivalent to
\[
 \begin{pmatrix}\operatorname{diag}(\lambda)&L\\ L^\top&I_n\end{pmatrix}
 \succeq0.
\]
The additional outcome inequalities are convex quadratic constraints.
If $D$ is specified by finitely many linear inequalities, linear
programming duality for the maximum over $D$ now gives a semidefinite
program. For the three pairs with exact scores there are $14$ rows
and $30$ unknowns. The symmetric solution has each $\lambda_j$ equal
to $1/[6(1+\sqrt3)^2]$ by averaging optimal certificates over
permutations preserving the pairs and using the value above.

An explicit certificate bounds the risk independently of any
optimality claim by a solver. An admissible covariance gives a lower
bound on the risk of all methods via Theorem~\ref{thm:floor}. These
two checks can certify a better factor on a particular design.

Chen, Valiant and Valiant~\cite[Section~2]{chen2020} use a
unit-box version to compare a linear rule with the best linear
rule. Appendix~\ref{app:more} explains why extracting the weights
from a singular covariance requires care. If $K$ is the convex hull
of an explicit list of points there is a separate exact formulation
for case~(a). Minimize $z$ subject to a risk of at most $z$ at each
listed point. These are convex quadratic constraints in the weights.
Convexity in the population extends the bound to the hull. The list
can be exponentially large.

\section{Three ways to ask for a vector}\label{sec:extensions}

Suppose a survey asks about employment, earnings and hours. We might
estimate three different averages from one scalar response per person.
Alternatively each person might give three numbers and we want their
mean vector. The distinction matters. In the second problem the
precision of a linear rule depends on the dimension if the restriction
is a bound on each person's \emph{total} squared length.

\subsection{Several targets from scalar readings}

\begin{theorem}[Several targets and a shifted center]\label{thm:vector}
In either case of Section~\ref{sec:setting}, a draw can specify a
matrix $B\in\mathbb R^{q\times N}$ and loss
$(Q-Bx)^\top\Omega(Q-Bx)$ for any positive semidefinite matrix
$\Omega$. One choice of draw-dependent linear weights has worst
expected loss at most $\pi/2$ times that of any method. For each
competitor, a single allowed population or tuple of laws supported
on at most two points per site witnesses the lower bound in
Theorem~\ref{thm:main} for the whole loss.
If a known center $x_0$ is added to the population or the outcome
laws, the same bound holds for affine weights.
\end{theorem}

The loss can ignore some directions entirely. A single instance can
measure all subgroup means, their pairwise contrasts or the error of
a reconstructed list. Probabilities in $[0,1]$ can be treated by
centering at $1/2$. With outcomes, center the readings as well as their
means before imposing the second-moment restriction.

\subsection{A complex reading at each site}

\begin{theorem}[Complex weights]\label{thm:complex}
Let $K_{\mathbb C}=\{x\in\mathbb C^N:(|x_j|^2)_j\in D\}$. In
case~(a) observe the selected coordinates of $x\in K_{\mathbb C}$.
In case~(b) observe independent samples of the selected laws with
means $x_j$ and second moments $\E|Y_j|^2\le d_j$ for a common $d\in D$.
Allow draw-dependent complex $B$ and Hermitian positive semidefinite
$\Omega$, with loss $(Q-Bx)^*\Omega(Q-Bx)$. Then some complex linear
rule has worst expected loss at most $4/\pi$ times that of any method.
Translations as in Theorem~\ref{thm:vector} allow an intercept.

The factor cannot be lowered, even for exact readings, $|x_j|\le1$
and the ordinary mean. The same sequence of sampling designs realizes
sharpness for real and complex inputs. In a second sharp family
for exact readings the draw selects which first Fourier coefficient
on the fourth roots of unity to estimate.
\end{theorem}

\subsection{A whole vector at each site}

Here each unit has $X_j\in\mathbb R^k$ and the design asks for
$\sum_j b_j X_j$ with known \emph{scalar} coefficients. An observation
reveals all $k$ components together. Loss is squared Euclidean distance.
For a standard Gaussian vector $G$ in $\mathbb R^k$ put
\[
  \mu_k=\E\norm G,\qquad
  \gamma_k=\frac{\mu_k^2}{k}
    =\frac{2}{k}
      \left(\frac{\Gamma((k+1)/2)}{\Gamma(k/2)}\right)^2 .
\]
These are the rank-constrained positive semidefinite Grothendieck
ratios of Bri\"et, de Oliveira Filho and Vallentin
\cite[Theorem~1]{briet2010}. Their role here is to measure how much
an estimator could gain by adapting to the readings.

\begin{theorem}[One system of weights in every dimension]\label{thm:balls}
Let $k\ge1$. For exact readings require $(\norm{X_j}^2)_j\in D$.
For independent outcomes require $\E\norm{Y_j}^2\le d_j$ for a
common $d\in D$, with $X_j=\E Y_j$. In either experiment a single
system of scalar weights, independent of $k$, has worst risk at most
$1/\gamma_k$ times that of any method.

In each fixed dimension no smaller factor works uniformly, even
for the ordinary mean and a unit bound at each site, and even if the
linear rule may use a different matrix for every reading and an
intercept. For outcomes this holds with any fixed positive number
of independent readings per sampled site.
\end{theorem}

Thus the factor is $\pi/2$ for one component, $4/\pi$ for two and
$3\pi/8$ for three. In general
$1\le1/\gamma_k\le1+1/k$ by~\eqref{eq:balls-dimension}.
In an infinite-dimensional real Hilbert space scalar weights are
exactly minimax. In finite dimensions the conclusion can already
hold at the rank of a hardest covariance, as described in
Appendix~\ref{app:extensions}.
For exact observations it suffices that $k$ be at least
the number of possible draws (Corollary~\ref{cor:draw-rank}).
The constant for two components agrees with
Theorem~\ref{thm:complex}, which also permits rotations by complex
coefficients and several complex targets.

\paragraph{Why the target matters.}
If arbitrary real matrices can replace $b_j$ in the \emph{target}
with exact readings, the worst factor returns to $\pi/2$ for every
$k$. Indeed flatten the population into $Nk$ scalars. Their squared
coordinates are required to lie in the compact convex set of
nonnegative arrays whose row sums lie in $D$.
Theorem~\ref{thm:vector} applies. Conversely the target can request
only the mean of the first components. Restrict the population to
the first axis for the lower bound and use the scalar comparison
method on those components for every population.
The allowance of matrix coefficients in the \emph{estimator} in
Theorem~\ref{thm:balls} has a different effect.

Proofs, including the common design, are in Appendix~\ref{app:extensions}.

\section{What follows, and what does not}\label{sec:use}

\paragraph{Surveys.} Theorem~\ref{thm:main} holds for every sampling plan with known chances, with strata, clusters or unequal chances. But common weights need not be good. Suppose that one number between $-1$ and $1$ is wanted and that it is seen with chance $\frac1{10}$. Weighting by the inverse probability multiplies it by $10$, and the worst error is $9$. The best weight is $1$, with the worst error $0.9$.

\paragraph{Experiments in which people influence each other.} Suppose that the result for a person depends on their own treatment and on those of their neighbours. Then each person has one unknown number for each combination, and the random assignment shows one of them. Karwa and Airoldi describe this as a sample from the longer list of all these numbers \cite[Section~3.3]{karwa2026}. So Theorem~\ref{thm:main} applies to every network and every assignment with known chances, if the results have known bounds.

\paragraph{Importance weighting.} Items are drawn with known chances, perhaps several times, and each time we see one noisy result. Wanted is the mean result for other chances. This is case~(b) if the results have known bounds. The usual importance weights depend only on the draw, even if they are normalised or cut off at some size. So all these estimates are weighted means.

\paragraph{What does not follow.}
\begin{itemize}
\item \emph{Unknown chances.} The theorem says nothing if the chances of the draw are unknown or depend on the numbers. It does not correct a survey that mostly angry people answer.
\item \emph{Single cases.} The theorem compares worst cases. At some numbers another method can be better by any factor. If the model in Section~\ref{sec:intro} is always right, the plain average has no error.
\item \emph{Other knowledge.} The set $D$ expresses bounds on squares and nothing else. With other knowledge the best weighted mean can be worse by any factor, even if $K$ is convex and contains $-x$ with every $x$ (Appendix~\ref{app:more}). The results of earlier models on the same questions are other knowledge too, and they can save many questions \cite{maiapolo2024,wu2026}.
\item \emph{Other data and other errors.} The draw must show the numbers or their outcomes one by one. We say nothing about linear measurements that mix several unknown numbers, confidence intervals, or non-quadratic measures of error. If a judge marks the answers with a bias, the scores contain this bias.
\end{itemize}

\paragraph{Additive measurement noise.}
The outcome restriction $\E Y^2\le d_j$ gives
$\operatorname{Var}Y\le d_j-x_j^2$. At $|x_j|=\sqrt{d_j}$ it
forces exact observations. If instead $Y=x_j+\xi$ and a fixed
nonzero noise law is allowed right up to the boundary, the proof
with outcomes supported on $\{-\sqrt{d_j},\sqrt{d_j}\}$ no longer applies. See
\cite{donoho1990} for the Gaussian sequence model; combining
missing entries with additive measurement noise requires separate
information-theoretic bounds.

\section{Related work}\label{sec:related}

\paragraph{Random observation and the source of the question.}
The benchmark here is the unrestricted minimax risk for the same
random information. Chen, Valiant and Valiant~\cite{chen2020}
posed the comparison in the introduction. Their semidefinite
relaxation controls the error of prescribed weights and leads to
an approximation algorithm within the linear class.
Brown-Cohen~\cite{browncohen2021} gave faster algorithms and
lower bounds. The minimum size of an experiment that can exhibit a
strict gap is a separate question.
A study in Tan and Syrgkanis's CausalSmith archive
\cite{causalsmith2026} considers off-policy evaluation under independent
treatment coins. It gives a finite program for optimal
linear rules and instance-dependent comparisons using a prior and a
fixed-sample ambiguity bound. It factors an optimal moment matrix,
samples uniformly on a sphere and uses a reflection in the observed
subspace to make the unobserved part orthogonal to \emph{every} rule.
The resulting bound loses a factor equal to the rank of that matrix.
We use a related reflection with normalized projections of the
individual coordinates. General restrictions on Fourier support
in~\cite{causalsmith2026} need not have the form of the square
constraints in Section~\ref{sec:setting}. The study also discusses the
universal comparison posed by Chen, Valiant and Valiant.
Other CausalSmith studies~\cite{csdesign} explore random regular networks
and scarce treatment quotas. Choosing a design or finding its sharp
minimax risk requires more than a bound on the ratio for each design.

\paragraph{The constants come from quadratic optimization.}
For fixed weights in the real unit box the loss is a positive
semidefinite quadratic form on signs. Relaxing signs to unit vectors
is the positive semidefinite Grothendieck problem
\cite{grothendieck1953,rietz1974,nesterov1998,friedlandlim}.
The factor $2/\pi$ and its Gaussian sign proof are classical.
Related uses of Gaussian rounding include
\cite{krivine1979,goemans1995,alon2006,braverman2013}.
The positive semidefinite restriction is essential when comparing
these constants with those for a general bilinear form.

The complex ratio $\pi/4$ appears in Ben-Tal, Nemirovski and
Roos~\cite[Eq.~(57)]{bental2003}. See also
Zhang and Huang~\cite{zhang2006}, So, Zhang and Ye~\cite{so2007}
and the orthogonal and unitary extensions in~\cite{bandeiraBK}.
Bri\"et, de Oliveira Filho and Vallentin~\cite{briet2010} give
$\gamma_k$ for the rank restriction. Their gap example in
Section~6 also gives the finite-rank ratio $\gamma_k/\gamma_r$
used below. Related sharp rescaling constants occur for rank-one
expansions~\cite{peng2026rescaling}.

A relaxation gap compares two maxima for one quadratic form.
Our problem requires two further steps. To bound the advantage of
arbitrary methods we round a population so that the Gaussian
prediction residual stays independent of everything the method
can see. To show that the resulting factor is needed, we construct
a sampling plan that defeats \emph{every} choice of weights, and
one nonlinear rule that works for \emph{every} population.
The second step uses first-level Fourier estimates
\cite{odonnell2014,kst1999,yu2026signs} and a correction that
acts only on the large observed effects.

\paragraph{Minimax linear estimation.}
In Gaussian sequence and white-noise models, linear rules can be
asymptotically minimax over ellipsoids~\cite{pinsker1980}.
For a bounded normal mean the exact least favorable prior can have
very few atoms~\cite{casella1981}. Universal comparisons for linear
functionals and vectors with quadratic constraints were developed by
Ibragimov and Khas'minskii~\cite{ibragimov1985}, Donoho, Liu and
MacGibbon~\cite{donoho1990}, and Donoho and Liu~\cite{donoho1991,donoho1994}.
For further background see~\cite{johnstone2011}. The geometry of the
constraint matters. Linear procedures can lose by unbounded factors
on other classes~\cite{cai2004,cai2005}.

Juditsky and Nemirovski~\cite{juditsky2018,juditsky2020} give
semidefinite recovery rules for indirect Gaussian observations with
a \emph{fixed} observation operator. Here the observation operator
is drawn at random and revealed. The choice of population must
precede this draw. The residual we need is therefore a weighted
sum of prediction errors for different operators under one common
covariance. Even zero observation noise leaves a statistical
question. For repeated independent observations from a common
law, related comparisons with additive estimators appear
in~\cite{juditsky2009,polyanskiy2026}. A related formulation in team
decision theory assigns a separate rule to each observation map.
Gattami~\cite[Eq.~(6.1)]{gattami} divides the quadratic cost by the
squared input norm at every nonzero input. Our criterion bounds
absolute squared error throughout a given set.

\paragraph{Surveys, experiments and choice of weights.}
The unit interval problem for simple random sampling has an exact
shrinkage solution~\cite{hodges1982,rinott2009}. Bickel and
Lehmann~\cite{bickel1981} study a different restriction on spread.
Stenger, Gabler and Schmidt~\cite{stenger2002} formulate survey
sampling as a linear game. See also
\cite{gabler1990,stenger1989} for minimax survey sampling and
\cite{aronow2026} for the effect of requiring unbiasedness.

The independent pairs at the start of this paper are a signed
version of a balanced assignment experiment. If $x_{i,1},x_{i,0}$
are the two scores, let the two potential outcomes be
$(1+x_{i,1})/2$ and $(1-x_{i,0})/2$. Their average effect is
the mean of the scores. The fair assignments and the recorded
values contain exactly the same information in the two experiments.
Hull~\cite[Theorem~1 and Corollary~1]{hull2026} and Sudijono,
Dobriban and Tchetgen Tchetgen~\cite{sudijono2026} give general
results for this problem. We use the three-pair calculation to
make the difference between minimax linear and unrestricted rules
explicit. Under interference, see~\cite{kandiros2026,karwa2026,delarue2026}
for minimax designs and restricted classes of estimators.

Covariate balancing, matching and minimax weighting allow a researcher
to impose restrictions linking the outcomes of different units
\cite{zubizarreta2015,kallus2020,armstrong2018,armstrong2021}.
Such information can also enter an augmented rule
\cite{hirshberg2021,benmichael2021}. Our bounds apply without any
such link. We evaluate a set of weights in expectation over the
sampling plan. Requiring good performance conditional on
\emph{each} sample is a different objective.

For model evaluation, repeating questions and sampling new questions
affect different sources of error~\cite{miller2024}. Scores of
earlier models can guide the choice of a smaller test
\cite{maiapolo2024}, and an adaptive design can use results as they
arrive~\cite{wu2026}. Here the list is chosen before the responses
are seen.

\section*{Use of AI}

Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed to the
mathematics, proof search, Gaussian residual, cube-construction,
independent-outcome, vector, complex, finite-design, Euclidean and
Hilbert arguments, Lean formalization, independent proof verification,
numerical checks, literature review and writing under the author's
direction. See Appendix~\ref{app:lean} for the scope and
dependencies of the formal proofs.

\appendix\small
\section{Proof of Theorem~\ref{thm:main} if the numbers are seen}\label{app:numbers}

A covariance matrix is a symmetric matrix $M$ with $v\T Mv\ge0$ for every vector $v$. Let $g=(g_1,\dots,g_N)$ be random with mean $0$ and $\E\,g_ig_j=M_{ij}$. If $\sum_{j\in A}w_jg_j$ is used to predict $b\cdot g$, the mean squared error is $(w-b)\T M(w-b)$, where $w_j=0$ for all $j$ outside $A$. So $\res_M(A,b)$ is the smallest value of this error over all such weights. The first theorem gives a floor for every method.

\begin{theorem}[Residual lower bound]\label{thm:floor}
Let $M$ be a covariance matrix. For every method $Q$ there are numbers $x$ with $x_j^2=M_{jj}$ for all $j$ at which the error of $Q$ is at least $\frac2\pi\,\E\res_M(A,b)$.
\end{theorem}

For the opening example put $p=1/(1+\sqrt3)$. With probability $p$
all six scores are a common fair sign. Otherwise each pair consists
of opposite signs, independently ordered. The covariance of two
scores from different pairs is $p$, and within one pair it is $2p-1$.
The target has variance $p$ and covariance $p$ with each score.
Thus the regression coefficients on the three observed scores all
equal $p/(1+2p)$. The residual variance is
$p-3p^2/(1+2p)=p^2$ in every draw, giving the lower bound
$2p^2/\pi\approx0.0853$.

\begin{proof}
We use three facts about normal random numbers. If $Z$ is normal with mean $0$ and variance $1$, then $\E|Z|=\sqrt{2/\pi}$. If numbers are jointly normal and one of them is uncorrelated with each of the others, then it is independent of all the others together. And every covariance matrix belongs to some normal vector.

Let $g$ be normal with mean $0$ and covariance matrix $M$. Let $x_j$ have the size $\sqrt{M_{jj}}$ and the sign of $g_j$, where $0$ counts as positive. We show that the error of $Q$, averaged over this random $x$, is at least the stated number. Then some fixed $x$ has at least this error.

\emph{Signs.} For all $i$ and $j$ we have
\begin{equation}\label{eq:signs}
\E\,x_jg_i=\sqrt{2/\pi}\;M_{ij}.
\end{equation}
If $M_{jj}=0$, both sides are $0$. Otherwise $g_i$ is the sum of $(M_{ij}/M_{jj})\,g_j$ and a part with mean $0$ that is uncorrelated with $g_j$, so independent of it. It contributes nothing, and $\E\,x_jg_j=\sqrt{M_{jj}}\;\E|g_j|=\sqrt{2/\pi}\;M_{jj}$.

\emph{The hidden part.} Fix the draw. Let $h$ be $b\cdot g$ minus its best linear prediction from the $g_j$ with $j$ in $A$. Then $\E\,hg_j=0$ for these $j$, because otherwise another weight for $g_j$ would give a smaller error. So $h$ is independent of all these $g_j$ together, and therefore of all that $Q$ sees. This gives $\E\,Qh=0$. But the wanted sum does contain $h$. By~\eqref{eq:signs}, and because $h$ is a weighted sum of the $g_i$,
\[\E\,(b\cdot x)\,h=\sqrt{2/\pi}\;\E\,(b\cdot g)\,h=\sqrt{2/\pi}\;\E\,h^2.\]
The last step holds because the prediction and $h$ are uncorrelated. So $\E\,(b\cdot x-Q)\,h=\sqrt{2/\pi}\;\E\,h^2$. By the Cauchy--Schwarz inequality the square of the left side is at most $\E\,(b\cdot x-Q)^2\cdot\E\,h^2$. Therefore
\[\E\,(b\cdot x-Q)^2\ \ge\ \tfrac2\pi\,\E\,h^2=\tfrac2\pi\res_M(A,b).\]
If $\E\,h^2=0$, there is nothing to show. Now take the mean over the draw.
\end{proof}

The second theorem says that some weighted mean does as well as the best linear prediction. It holds for every nonempty compact convex set of covariance matrices.

\begin{theorem}[Weights that match linear prediction]\label{thm:weights}
Let $\MM$ be a set of covariance matrices that is not empty and is convex, closed and bounded. There are weights $w$ and a matrix $M_0$ in $\MM$ such that
\[\E\,(w-b)\T M\,(w-b)\ \le\ \E\res_{M_0}(A,b)\qquad\text{for all $M$ in $\MM$.}\]
\end{theorem}

So one choice of weights serves for all matrices in $\MM$. No matrix in $\MM$ makes prediction harder than $M_0$, so we call $M_0$ a \emph{hardest matrix}. For the three topics, let $\MM$ be the set of all covariance matrices with diagonal entries of at most $1$. Then the matrix $M$ from above is a hardest one, and the weight $p/(1+2p)\approx0.211$ works on each observed score.

\begin{proof}
Let $f(w,M)=\E\,(w-b)\T M\,(w-b)$. This function is continuous, convex in the weights $w$ and linear in $M$. Since $\MM$ is convex, closed and bounded, the minimax theorem \cite{sion1958} gives
\[\inf_w\max_{M\in\MM}f(w,M)=\max_{M\in\MM}\inf_wf(w,M)=\max_{M\in\MM}\E\res_M(A,b).\]
In the last step the weights are chosen for each draw separately. The maximum on the right is attained at some $M_0$, because an infimum of continuous functions of $M$ is upper semicontinuous. It remains to show that some weights attain the infimum on the left.

Large weights are of no use for this. Take a matrix $M_*$ in $\MM$ for which the space of all $v$ with $M_*v=0$ has the smallest dimension. Then $M_*v=0$ implies $Mv=0$ for every $M$ in $\MM$. To see this, look at $\frac12(M_*+M)$, which also lies in $\MM$. If it maps $v$ to $0$, then $v\T M_*v+v\T Mv=0$, so both terms are $0$. This is the smallest value of both forms, so $M_*v=0$ and $Mv=0$. So its null space lies in that of $M_*$. Its dimension is not smaller, so the two null spaces are equal, and $M$ is $0$ on them.

Change the weights of one draw by a vector $v$ with $M_*v=0$ and $v_j=0$ outside $A$. Then $Mv=0$, and $f(w,M)$ stays the same for every $M$ in $\MM$. So we only need weights orthogonal to all these $v$, and weights $0$ for draws of probability $0$. Among them, $\E\,w\T M_*w$ is $0$ only for $w=0$. So $f(w,M_*)$ grows without bound if the weights grow, and so does $\max_Mf(w,M)$. It is continuous in $w$, so it attains its infimum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Let $\MM$ be the set of all covariance matrices whose diagonal $(M_{11},\dots,M_{NN})$ lies in $D$. This set is convex and closed, because $D$ is. It is bounded, because $|M_{ij}|\le\frac12(M_{ii}+M_{jj})$. For every allowed $x'$ it contains the matrix with the entries $x'_ix'_j$, so it is not empty. For this matrix $(w-b)\T M\,(w-b)$ is $((w-b)\cdot x')^2$, and its mean over the draw is the error of the weights $w$ at $x'$. Take $w$ and $M_0$ from Theorem~\ref{thm:weights}, and let $V=\E\res_{M_0}(A,b)$. The error of $w$ is at most $V$ at every allowed $x'$. By Theorem~\ref{thm:floor} the error of $Q$ is at least $\frac2\pi V$ at some $x$ with $x_j^2=(M_0)_{jj}$ for all $j$. These squares form a list in $D$, so $x$ is allowed.
\end{proof}

This also proves~\eqref{eq:chain}, because $V$ is the maximum of $\E\res_M(A,b)$ over $\MM$. To attain $F_{\min}$, apply Theorem~\ref{thm:weights} to the convex hull of the matrices with the entries $x_ix_j$, for all $x$ in $K$.

\section{Proof of Theorem~\ref{thm:main} if only outcomes are seen}\label{app:noise}

We call $(M,d)$ a \emph{pair} if $d$ is a list in $D$ and $M$ is a covariance matrix with $M_{jj}\le d_j$ for all $j$. For a pair let $g$ be normal with mean $0$ and covariance matrix $M$. For each draw and each entry $j_l$ of its list let $g'_l=g_{j_l}+\zeta_l$, where $\zeta_l$ is normal with mean $0$ and variance $d_{j_l}-M_{j_lj_l}$ and independent of everything else. So $g'_l$ has the variance $d_{j_l}$. The covariance matrix of all $g_j$ and all $g'_l$ of all draws is a linear function of the pair. The pairs form a convex, closed and bounded set that is not empty, and so do these covariance matrices. We apply Theorem~\ref{thm:weights} to them, with the $g'_l$ of the draw as the numbers seen and $b\cdot g$ as the wanted sum. This gives weights and a hardest pair. For every pair the error of these weights is at most $V$, the mean error of the best linear prediction for the hardest pair.

\emph{The weights.} Take any allowed laws. Let $x_j$ be their means and $s_j$ their mean squares, and let $d$ be a list in $D$ with $s_j\le d_j$ for all $j$. In a draw the mean squared error of the weights is
\[\Bigl(\sum_lw_lx_{j_l}-b\cdot x\Bigr)^2+\sum_lw_l^2\,(s_{j_l}-x_{j_l}^2).\]
It does not fall if we replace every $s_j$ by $d_j$. After that it is the error of the weights for the pair of $d$ and the matrix with the entries $x_ix_j$. This is a pair, because $x_j^2\le s_j\le d_j$. So the error of the weights is at most $V$.

\emph{The floor.} Take the hardest pair. Let $Y_l$ have the size $\sqrt{d_{j_l}}$ and the sign of $g'_l$. Let $x_j$ be the conditional mean, given $g$, of a number with the size $\sqrt{d_j}$ and the sign of $g_j+\zeta$, where $\zeta$ is normal with mean $0$ and variance $d_j-M_{jj}$ and independent of $g$. Given $g$, the $Y_l$ in each draw are independent with means
$x_{j_l}$ and laws supported on $\{-\sqrt{d_{j_l}},\sqrt{d_{j_l}}\}$.
If $d_j=M_{jj}$, the added variance vanishes and the conditional
law at site $j$ is a point mass. If $d_j=0$, the outcome is zero.
So $g$ fixes a choice of allowed laws, and we average the error of $Q$ over $g$. The variance of $g_j+\zeta$ is $d_j$, so the argument for~\eqref{eq:signs} gives $\E\,x_jg_i=\sqrt{2/\pi}\,M_{ij}$ again. Also $\E\,x_j\zeta_l=0$. Let $h$ be $b\cdot g$ minus its best linear prediction from the $g'_l$ of the draw. It is independent of the $Y_l$, and $\E\,(b\cdot x)h=\sqrt{2/\pi}\;\E\,h^2$ as before. The proof of Theorem~\ref{thm:floor} now gives a mean error of $\frac2\pi V$ or more, and some choice of laws has at least this error. This proves Theorem~\ref{thm:main}(b) with $a_j=\sqrt{d_j}$.\hfill\qedsymbol

\section{Proof that no smaller factor is enough}\label{app:sharp}

We prove Theorem~\ref{thm:sharp} for the design in Section~\ref{sec:sharp}, first for scores that are seen. The bounds~\eqref{eq:weights} and~\eqref{eq:method} hold for all $r$, for all $m$ from $1$ to $N/2$ and for all $t\ge0$.

\paragraph{Weighted means.} Take any weights, and let $F$ be their largest error at scores that are all $1$ or $-1$. In each draw let $W_0$ be the sum of the weights of the questions without the picked feature, let $W_1$ be the sum of the weights of the others, and let $m'\le m$ be the number of these others. Let $\norm{\,\cdot\,}$ be the root mean square over the draw. We use three cases.
\begin{itemize}
\item If all scores are $1$, the estimate is $W_0+W_1$ and should be $1$. So $\norm{W_0+W_1-1}\le\sqrt F$.
\item If the scores are independent random signs, the mean squared error in a draw is the sum of $(\text{weight}-\frac1N)^2$ over all questions. By the Cauchy--Schwarz inequality the $m'$ sampled questions alone contribute at least $(W_1-\frac{m'}N)^2/m'$. So $\norm{W_1-\frac{m'}N}\le\sqrt{mF}$.
\item If one random feature decides, the estimate should be $0$. With chance $\frac1r$ it is the feature that the draw picks, and then the estimate is $W_1-W_0$. So $\norm{W_1-W_0}\le\sqrt{rF}$.
\end{itemize}
Now $2\bigl(W_1-\frac{m'}N\bigr)-(W_1-W_0)-(W_0+W_1-1)=1-\frac{2m'}N\ge1-\frac{2m}N\ge0$. So $1-\frac{2m}N\le(2\sqrt m+\sqrt r+1)\sqrt F$, or
\begin{equation}\label{eq:weights}
F\ \ge\ \frac{(1-2m/N)^2}{(1+\sqrt r+2\sqrt m)^2}.
\end{equation}
As $r$ grows, $r$ times the right side tends to $1$, because $m/r$ and $m/N$ tend to $0$.

\paragraph{Another method.} Let $\Delta$ be half the difference between the mean of the $m$ sampled scores and the mean of the seen half. It estimates the effect $e_i$. Choose a number $t\ge0$. The method takes the mean of the seen half and adds a correction. The correction is $\Delta-t$ if $\Delta>t$, it is $\Delta+t$ if $\Delta<-t$, and it is $0$ otherwise. By~\eqref{eq:effect} the method is wrong by the difference between the correction and $e_i$.

Suppose first that $|\Delta-e_i|\le t$. Then the correction lies between $0$ and $e_i$. It differs from $\Delta$ by at most $t$, and so from $e_i$ by at most $2t$. So the method is wrong by at most $\min(|e_i|,2t)$. If $|\Delta-e_i|>t$, it is wrong by at most $2$, because $|\Delta|$ and $|e_i|$ are at most $1$. This happens only if the mean of the $m$ sampled scores misses the mean of all questions with the feature by more than $2t$. By Hoeffding's inequality the chance of this is at most $2e^{-2mt^2}$. Each feature is picked with chance $\frac1r$. So the error of the method is at most $\tau^2/r+8e^{-2mt^2}$, where $\tau^2$ is the sum of $\min(|e_i|,2t)^2$ over all features.

\paragraph{Many small effects.} It remains to bound $\tau$. Let $e'_i$ be $e_i$, cut off at $\pm2t$, so that $\tau^2=\sum(e'_i)^2$. Because all scores lie between $-1$ and $1$,
\[\tau^2\ \le\ \sum_ie'_ie_i\ =\ \text{mean of }x(u)\sum_ie'_iu_i\ \le\ \text{mean of }\Bigl|\sum_ie'_iu_i\Bigr|\ \le\ \sqrt{2/\pi}\;\tau+2t.\]
The means are over all questions $u$, and the last step is Lemma~\ref{lem:signs} below. Since $\sqrt{2/\pi}\;\tau$ is at most half of $2/\pi+\tau^2$, this gives $\tau^2\le2/\pi+4t$. So the error of the method is at most
\begin{equation}\label{eq:method}
\frac1r\Bigl(\frac2\pi+4t\Bigr)+8e^{-2mt^2}.
\end{equation}
O'Donnell~\cite[Section~5.4, Theorem~5.16]{odonnell2014} gives a two-sided estimate with a universal constant. For the upper estimate we use the constant~$1$ (Lemma~\ref{lem:signs} below).

The effects $e_i$ are the first-level Fourier coefficients of the score function on the uniform cube. For the underlying bound on sums of signs, see also K\"onig, Sch\"utt and Tomczak-Jaegermann \cite{kst1999} and Yu \cite[Theorems~1 and~2]{yu2026signs}. Ky \cite[Proposition~13.1]{ky2026noise} gives a quadratic error term for bounded scores ($\tau^2\le2/\pi+2t^2$). Ky and Dang \cite[Conjecture~1 and Proposition~1]{kydang2026} proposed a sharper bound in terms of odd majorities, and \cite[Theorem~1.1 and Corollary~1.4]{turturean2026} reports a computer-assisted proof (not independently audited here). The bound~\eqref{eq:method} uses only the earlier sign bound in Lemma~\ref{lem:signs}.

\paragraph{A sharper finite comparison.}\label{par:finite-clipped}
We can keep the same method and charge it only for the amount by
which its noise exceeds the threshold. We apply the scalar soft-threshold risk bounds of
Averkamp and Houdr\'e \cite[proof of Theorem~2.1, (2.7)--(2.8)
and Remark~2.3]{averkamp2003}. See also the normal-means version
in \cite[Section~2.7, p.~42]{johnstone2011}.
For clarity we recall the pointwise argument, since here the
noise law depends on the feature and the scores.

Write $S_t(z)=\max(z-t,0)+\min(z+t,0)$ and
$\xi=\Delta-e_i$, conditional on drawing feature~$i$.
Then $\E\xi=0$ and $\E\xi^2\le1/(4m)$. For $e=e_i\ge0$ we have
\[
 |S_t(e+\xi)-e|\le|\xi-t|,\qquad
 |S_t(e+\xi)-e|\le\max\{e,(|\xi|-t)_+\}.
\]
Indeed, below the upper threshold the estimate is between
$e+\xi-t$ and zero. Above it the error is $\xi-t$.
An error larger in magnitude than $e$ is possible only on the
two outer pieces, where its magnitude is $|\xi|-t$.
Reverse signs for $e<0$. Squaring and using both bounds gives
\begin{equation}\label{eq:clipped-risk}
 \E\bigl(S_t(\Delta)-e_i\bigr)^2
 \le \min\{e_i^2,t^2+1/(4m)\}+\E (|\xi|-t)_+^2.
\end{equation}
Suppose $t^2+1/(4m)\le1/4$. Then the sum of the minima over
features is at most $3/4$. To see this, let $Z_i$ be independent
random signs with mean $\min(1,1/(2|e_i|))$, interpreted as one at
zero. The bounded function $g(u)=\E_Z x(u\odot Z)$ has first-level
coefficients $a_i$ equal to $e_i$ clipped at $\pm1/2$. The sum of
the minima is at most $W=\sum_i a_i^2$.

Here is a short proof of $W\le3/4$ \cite[technical supplement,
Corollary~III.2.2, $p=1/3$]{kydang2026}, adapting Ky's cosine
argument~\cite[p.~8]{ky2026noise}. For uniform $U$ on the cube,
choose a sign $Y$ with $\E[Y\mid U]=g(U)$. Put $L=\sum_i a_iU_i$.
Then $\E[U_iY]=a_i$, so $\E(L-Y)^2=1-W$. Also
\[
 \pi(W-3/4)\le \E\cos(\pi(L-Y))=-\prod_i\cos(\pi a_i)\le0 .
\]
The first inequality uses $\cos(\pi s)\ge\pi(1/4-s^2)$.
The difference is even and vanishes at $s=1/2$. Its derivative
$\pi(2s-\sin(\pi s))$ is nonpositive on $[0,1/2]$ by concavity
of sine on $[0,\pi/2]$ and nonnegative for $s\ge1/2$.

The remaining term in~\eqref{eq:clipped-risk} admits two simple
estimates. First, for $\lambda>0$ we have
$(q_+)^2\le 4 e^{\lambda q-2}/\lambda^2$ by
$y\le e^{y-1}$ at $y=\lambda q/2$ when $q>0$.
Apply this twice, with $q=\pm\xi-t$. These positive parts cannot
both be positive. Using the exponential moment estimate of
Hoeffding~\cite{hoeffding1963} for the average of $m$ independent
centered variables in intervals of length one gives
\begin{equation}\label{eq:excess-mgf}
 \E (|\xi|-t)_+^2\le
 \frac8{\lambda^2}\exp\!\left(-2-\lambda t+\frac{\lambda^2}{8m}\right).
\end{equation}
Take $r=57^2$, $m=13$, $t=12/25$ and $\lambda=29$. The exponent
is below $-47/6$, and $e^{47/6}>2500$ by summing through degree
$15$. The risk times $r$ is at most $3/4+8r/(29^2\cdot2500)$.
By~\eqref{eq:weights} the ratio exceeds $1.0021$, using
$\sqrt{13}<3.606$ and $2^r>2^{100}$.

The second bound uses only integers. Take $m=10$, $t=474/1000$
and $r=2500$. Adding one to the sampled scores and dividing by two
gives independent numbers in $[0,1]$ with common mean $p$.
Their average minus $p$ is $\xi$. By convexity, rounding them
independently to zero or one with conditional mean unchanged can
only increase $\E(|\xi|-t)_+^2$ \cite[Lemma~4.3]{bentkus2004}.
The rounded sum has law $\mathrm{Bin}(10,p)$. By symmetry let
$p\le1/2$ and choose $0\le j<500$ with $j\le1000p\le j+1$.
An upper bound for the expectation multiplied by $1000^{12}$ is
\[
 \sum_{k=0}^{10}\binom{10}k(j+1)^k(1000-j)^{10-k}
 \bigl[\max\{100k-j-474,j+1-100k-474,0\}\bigr]^2 .
\]
Each factor uses its larger endpoint. The maximum of these $500$
integers is attained at $j=357$ and is less than $4\cdot10^{30}$.
Thus the risk times $r$ is at most $3/4+2500\cdot4\cdot10^{-6}=0.76$.
The ratio again exceeds $1.001$ by~\eqref{eq:weights}, using
$\sqrt{10}<3.16228$ and $2^r>2^{100}$.

\paragraph{The limiting ratio.} Now return to $m=\lceil\sqrt r\,\rceil$ and take $t=r^{-1/8}$. Then $mt^2\ge r^{1/4}$, so $r$ times the bound~\eqref{eq:method} tends to $2/\pi$ as $r$ grows. The quotient of the bounds~\eqref{eq:weights} and~\eqref{eq:method} tends to $\pi/2$, so for large $r$ it is more than $c$.

\paragraph{If only outcomes are seen.} Now we see $k$ outcomes between $-1$ and $1$ for each picked question. In the three cases above all scores are $1$ or $-1$. Let all outcomes of a question be equal to its score. Then its outcomes act like the score with the sum of their weights, and~\eqref{eq:weights} holds again. The other method uses only the first outcome of each picked question. Imagine such an outcome for every question. This gives $N$ independent numbers between $-1$ and $1$. The method estimates their mean, and the bound~\eqref{eq:method} holds for this. Their mean differs from the wanted mean by a random number with mean square of at most $\frac1N$. So the root of the error grows by at most $1/\sqrt N$, which is tiny against $1/\sqrt r$. The limits stay the same. The three cases use only the values $1$ and $-1$, so no smaller factor is enough for right and wrong answers either.\hfill\qedsymbol

The next estimate also enters the vector comparison. We give the
cosine argument from the supplementary material to~\cite{whichstepsigns}
in integral form.

\begin{lemma}[Small coefficients]\label{lem:signs}
Let $|c_i|\le\delta$ for $1\le i\le r$ and put $\tau=(\sum_i c_i^2)^{1/2}$. Then the mean of $|c_1u_1+\dots+c_ru_r|$ over all $u$ in $\{-1,1\}^r$ is at most $\sqrt{2/\pi}\;\tau+\delta$.
\end{lemma}

\begin{proof}
The case $\tau=0$ is immediate. By scaling take $\tau=1$.
Write $S=\sum_i c_i u_i$ and let $Z$ be standard normal. We compare
their mean absolute values using
\[
 \int_0^\infty\frac{1-\cos(tx)}{t^2}\,dt=\frac{\pi}{2}|x|.
\]
Indeed, substitute $t^{-2}=\int_0^\infty s e^{-st}\,ds$ and integrate
first in $t$ by Tonelli's theorem. This gives
$\int_0^\infty x^2/(s^2+x^2)\,ds$.

For $0\le t\le T=\pi/(2\delta)$ each $\cos(tc_i)$ is nonnegative,
and independence gives
\[
 \E\cos(tS)=\prod_i\cos(tc_i)
 \ \ge\ e^{-t^2/2}\left(1-\frac{t^4}{4}\sum_i c_i^4\right).
\]
If the right side is positive, each $v_i=t^2c_i^2/2$ lies in $[0,1]$.
Then $\cos(tc_i)\ge1-v_i\ge e^{-v_i}(1-v_i^2)$ by $1+v_i\le e^{v_i}$.
Multiplying and using $\prod_i(1-v_i^2)\ge1-\sum_i v_i^2$ gives the bound.

Since $\E\cos(tZ)=e^{-t^2/2}$, $\sum_i c_i^4\le\delta^2$ and $t^2e^{-t^2/2}\le2/e$,
the integrand below is at most $\delta^2/(2e)$ up to $T$.
Beyond $T$ we use $2/t^2$. Thus
\[
 \E|S|-\sqrt{2/\pi}
 =\frac2\pi\int_0^\infty\frac{\E\cos(tZ)-\E\cos(tS)}{t^2}\,dt
 \le\frac2\pi\left(\frac{T\delta^2}{2e}+\frac2T\right)
 =\left(\frac1{2e}+\frac8{\pi^2}\right)\delta<\delta .
\]
\end{proof}

\section{Vector and complex comparisons}\label{app:extensions}

\subsection{One population for all the targets}

\begin{proof}[Proof of Theorem~\ref{thm:vector}]
In draw $\omega$ diagonalize the loss as
$\Omega_\omega=U_\omega^\top\operatorname{diag}(\lambda_{\omega s})U_\omega$
with $U_\omega$ orthogonal. Put
$Z=\sum_{\omega,s}p_\omega\lambda_{\omega s}$, where $p_\omega$ is
the draw probability. If $Z=0$ every rule has zero loss. Otherwise
split the draw into pairs $(\omega,s)$ of probability
$p_\omega\lambda_{\omega s}/Z$. Keep exactly the same observations
and ask for row $s$ of $U_\omega B_\omega x$.

Theorem~\ref{thm:main} gives weights for this scalar problem. Stack
their predictions in a column for each $\omega$ and apply
$U_\omega^\top$. For a competitor $Q$ use row $s$ of $U_\omega Q$
as its scalar prediction on the corresponding pair. Both original
risks are $Z$ times the scalar risks, population by population.
The scalar witness for this competitor therefore works for all
rows together. Zero eigenvalues cause no problem since we only
invert $U_\omega$.

For a known shift subtract the center at every observed position,
apply the centered rule, and add $B_\omega x_0$. Every competitor
translates back as well. This preserves the loss and makes the
linear rule affine.
\end{proof}

There is also a useful converse about intercepts.
For a symmetric class, compare an affine rule at a population
and its negative. Reflect all outcome laws in the second experiment.
Averaging the two risks gives the risk of the linear part plus the
nonnegative expected squared length of the intercept in the given
loss. Thus sharpness against linear rules also excludes any smaller
factor for affine rules in these centered problems.

\subsection{Finite phase rounding and independent readings}

\begin{proof}[Upper bound in Theorem~\ref{thm:complex}]
The unitary version of the splitting argument reduces the task to a
single scalar target $b^*x$ per draw. We use proper complex Gaussian
variables, so $\E gg^*=M$ and $\E gg^\top=0$. They can be obtained
as linear images of independent complex variables whose real and
imaginary parts are independent normals of variance $1/2$.

For exact observations let $d=\operatorname{diag}M\in D$ and write
$g'_\ell=g_{j_\ell}$. In the outcome case let $d\in D$ and
$M_{jj}\le d_j$. Write $g'_\ell=g_{j_\ell}+\zeta_\ell$, where the
$\zeta_\ell$ are independent of $g$ and each other, with complex
Gaussian variances $d_{j_\ell}-M_{j_\ell j_\ell}$. The same
least-squares argument as in Theorem~\ref{thm:weights} applies over
the real vector space of Hermitian matrices. Indeed the expected
quadratic loss for weights predicting $w^*g'$ is affine in $(M,d)$
and convex in the real and imaginary parts of $w$. The feasible
pairs form a compact convex set. The argument for attainment after
removing common null directions is unchanged. Write $V_{\mathbb C}$
for the common value and fix a maximizing pair.
Using $M=xx^*$ for actual means gives the risk bound $V_{\mathbb C}$
for the selected weights. In the outcome case this uses
$\operatorname{Var}(Y_j)\le d_j-|x_j|^2$ and independence, just as
in Appendix~\ref{app:noise}.

Let $P_m$ replace a nonzero complex number by the nearest $m$th
root of unity in angle, breaking ties measurably and assigning $1$
at zero. For $Z$ standard proper complex Gaussian,
\[
 a_m=\E[P_m(Z)\overline Z]
     =\frac{\sqrt\pi}{2}\frac{\sin(\pi/m)}{\pi/m}.
\]
Indeed the modulus has density $2r e^{-r^2}$, independently of the
uniform angle. The rounding error is uniform between $-\pi/m$ and
$\pi/m$. This is the finite phase rounding of
So, Zhang and Ye \cite[Lemma~2 and Theorem~1]{so2007}.
Finite phases let us test a method on finitely many observations
even if the method is discontinuous.

For each draw let $h$ be the residual after projecting $b^*g$ onto
the complex linear span of the $g'_\ell$. Orthogonality and proper
joint normality make $h$ independent of the full observation vector
$g'$. This also holds for a singular covariance by representing
all variables in the span of independent standard normals.
Put $Y_\ell=\sqrt{d_{j_\ell}}P_m(g'_\ell)$. For exact observations
the population is $x_j=\sqrt{d_j}P_m(g_j)$. For independent outcomes
the population consists of the laws, conditional on $g$, of
\[
 \sqrt{d_j}P_m(g_j+\zeta),\qquad
 \E|\zeta|^2=d_j-M_{jj},
\]
where $\zeta$ is a fresh independent Gaussian. Define $x_j$ to be
this conditional mean. These laws have second moments $d_j$,
are fixed across draws given $g$, and supply independent outcomes
even on repeated visits.

To compute the correlation in either case, put $T=g_j+\zeta$ using
fresh noise of variance zero for exact readings. When $d_j>0$,
regressing $h$ on $T$ gives
\[
 \E[x_j\overline h]
  =\sqrt{d_j}\,\E[P_m(T)\overline h]
  =a_m\,\E[T\overline h]
  =a_m\,\E[g_j\overline h].
\]
The first equality uses independence of the fresh noise from the
draw's actual noises. For $d_j=0$ both sides vanish. Since $Q(Y)$ is
independent of the centered $h$,
\[
 \E[(b^*x-Q(Y))\overline h]=a_m\,\E|h|^2,\qquad
 \E|b^*x-Q(Y)|^2\ge a_m^2\,\E|h|^2 .
\]
Average over draws. For each $m$, the competitor's worst risk is at
least $a_m^2 V_{\mathbb C}$. Let $m$ tend to infinity. Only the
constant is taken to the limit, so no continuity or attainment
assumption on the competing rule enters. The shift argument for
Theorem~\ref{thm:vector} works verbatim.
\end{proof}

\subsection{One choice of weights for every dimension}

\begin{proof}[Upper bound in Theorem~\ref{thm:balls}]
For exact observations the loss of scalar weights in a draw is
$v^\top Mv$, where $v$ is the coefficient discrepancy and $M$ the
Gram matrix of the $X_i$. Here and below $\ell_\omega(M)$ denotes the residual
$\res_M(A,b)$ for that draw. Dropping the rank restriction gives the
relaxation of Theorem~\ref{thm:weights}. Its weights have risk at most
$V$ for every $k$.

We prove a sharper lower bound at each feasible $M$. For
$r\ge\max(k,\operatorname{rank}M)$ the factor is
$\gamma_k/\gamma_r$, which is at least $\gamma_k$ by Cauchy--Schwarz.
Write $M$ as the Gram matrix of $u_i\in\mathbb R^r$. This is a compact-group
averaging argument~\cite{steincompact}. Compare the sphere and
residual reflection in the off-policy study~\cite{causalsmith2026}
and the rounding of~\cite{briet2010}. For the spherical
projection and the same ratio in the two-sided problem see
Bri\"et, Buhrman and Toner~\cite[Theorem~1 and Lemma~4]{briet2011}. Let $P$ be the
first $k$ rows of a Haar-uniform orthogonal matrix of order $r$. Then
\[
 \E\norm{Pu}=\frac{\mu_k}{\mu_r}\norm u,\qquad
 \E\norm{Pu}^2=\frac{k}{r}\norm u^2 .
\]
Indeed the moments depend only on the length. Averaging over a standard
Gaussian $u$ determines both constants since $Pu$ is standard Gaussian
conditionally on $P$.

Set $X_i=\norm{u_i}\,Pu_i/\norm{Pu_i}$ using a fixed unit direction
when the denominator vanishes. If $h\perp u_i$, reflecting $P$ on the
right across $h^\perp$ fixes $X_i$ and negates $Ph$. Decomposing $h$
along and perpendicular to $u_i$ therefore gives
\[
 \E\langle X_i,Ph\rangle=\frac{\mu_k}{\mu_r}\langle u_i,h\rangle .
\]
In each draw put $h=\sum_i(b_i-w_i)u_i$ for a best linear prediction
under $M$. Then $h$ is perpendicular to every observed vector, and
$\langle\sum_i b_i u_i,h\rangle=\norm h^2=\ell_\omega(M)$.
The same reflection fixes every answer $Q$ computed from the observed
$X_i$. Thus for a bounded Borel method,
\[
 \E\left\langle\sum_i b_iX_i-Q,Ph\right\rangle
   =\frac{\mu_k}{\mu_r}\ell_\omega(M),\qquad
 \E\left\|\sum_i b_iX_i-Q\right\|^2
   \ge\frac{\gamma_k}{\gamma_r}\ell_\omega(M)
\]
by Cauchy--Schwarz, with zero residual immediate.

For an arbitrary method, quantize each reading to the first point
within $\varepsilon$ on a finite net of its prescribed sphere.
This composite method is bounded and Borel. Its answer is unchanged
if we instead quantize the population and use the original method.
The new population is admissible and the targets move by at most
$\varepsilon\sum_i|b_i|$ in each draw. The $L^2$ triangle inequality,
averaging over draws and rotations and letting $\varepsilon\downarrow0$,
gives the same uniform lower bound. In particular the weights are
exactly minimax if a maximizing $M$ has rank at most $k$.

For independent outcomes, write $j(l)$ for the site read in slot $l$
of the current draw. Let $a_l$ be its scalar weight and
$v_j=\sum_{l:j(l)=j}a_l-b_j$. Independence gives conditional risk
\[
 \Big\|\sum_j v_jX_j\Big\|^2+
 \sum_l a_l^2\big(\E\norm{Y_{j(l)}}^2-\norm{X_{j(l)}}^2\big).
\]
Allow a positive semidefinite Gram matrix $M$ with $M_{jj}\le d_j$
and $d\in D$. Replacing second moments by $d$ gives the relaxation
\[
 v^\top Mv+\sum_l a_l^2(d_{j(l)}-M_{j(l)j(l)}).
\]
This is the scalar outcome relaxation. Its minimax weights work in
every dimension. Indeed each slot can be represented by a scalar
with a common site effect of covariance $M$ and its own independent
noise of variance $d_{j(l)}-M_{j(l)j(l)}$. The target uses the site
effects alone. Write $\ell_\omega(M,d)$ for the minimum in draw
$\omega$. We prove a lower bound of $\gamma_k\E_\omega\ell_\omega(M,d)$
for every feasible pair. Maximization over these pairs will therefore
give the claimed comparison with the minimax weights.

Replace each site $j$ by $n$ copies $(j,r)$ with covariance
\[
 C_{(j,r),(h,s)}=M_{jh}+
 \mathbf 1_{\{(j,r)=(h,s)\}}(d_j-M_{jj}).
\]
This is positive semidefinite by construction. Give each slot an
independent uniform tag in $\{1,\ldots,n\}$ and reveal the indicated
copy. The target coefficient of each copy is $b_j/n$. Apply the
exact lower bound at $C$. Every population it tests gives, at each
site, a uniform empirical law on vectors of squared length $d_j$.
Ignoring the tags and passing the ordered readings to the original
method gives exactly its risk for these independent laws, including
when tags coincide. The tags are part of the randomized design,
so the exact problem allows the weights to depend on them. The
following argument handles even that freedom.

Let $m$ bound the number of slots per draw and take $n>m$.
With probability at least $1-m^2/n$ all tags are distinct, by a union bound over
pairs of slots in this draw. On that
event extend arbitrary weights by zero to all copies, calling them
$a_{jr}$. The first term of the relaxation is unchanged. For the
second, Cauchy--Schwarz gives
\[
 \sum_r(a_{jr}-b_j/n)^2
 \ge \sum_r a_{jr}^2-\frac{(\sum_r a_{jr})^2}{n}
 \ge (1-m/n)\sum_r a_{jr}^2 .
\]
Thus the exact residual is at least $(1-m/n)\ell_\omega(M,d)$
on this event and is nonnegative otherwise. Averaging and sending
$n$ to infinity proves the claim, even for a competitor tested only
on finite laws supported on spheres.
\end{proof}

\begin{corollary}[Few possible draws]\label{cor:draw-rank}
For exact readings let $m$ count draws of positive probability.
The factor in Theorem~\ref{thm:balls} can be replaced by
$\gamma_r/\gamma_k$ with $r=\max(k,\min(N,m))$.
More precisely one may take $r=\max(k,s)$, where $s$ is the
dimension of the span of the regression residuals of a maximizing
Gram matrix, omitting draws of probability zero.
\end{corollary}

\begin{proof}
In the representation above let $L$ be the span of the $h_\omega$.
Project every $u_i$ orthogonally onto $L$. In each draw the same
coefficients give the same residual, still perpendicular to each
observed vector. Thus every positive-probability residual value is
preserved and the new Gram matrix has rank at most $s\le\min(N,m)$.

The new radii $a_i$ may be smaller than the prescribed radii $d_i^{1/2}$.
Transfer the method's risk guarantee one site at a time. Replace a
vector of length $a_i$ by a random antipodal endpoint of length
$d_i^{1/2}$ in its direction, with probabilities chosen to preserve
its mean. At zero use any direction with fair signs. Take the probability-weighted average of the
procedure's two answers when this site is observed and keep its
answer otherwise. Since the target is linear, convexity of squared
loss bounds the resulting risk by the average of the original risks.
This is the endpoint interpolation used for bounded scalar outcomes by
Hull~\cite[proof of Theorem~1, Step~3]{hull2026}.
Applying the finite-rank lower bound to the transformed method proves
the claim without requiring downward closure of $D$.
\end{proof}

\paragraph{Sharpness of the comparison with the relaxation.}\label{par:relaxation-gap}
For $1\le k\le m$ and exactly $m$ possible draws,
$\gamma_k/\gamma_m$ is the best uniform lower bound on the
minimax risk \emph{divided by $V$}. Take an increasingly uniform
finite cloud $u_1,\dots,u_N$ on the unit sphere of $\mathbb R^m$.
Draw $a\in\{1,\dots,m\}$ uniformly, reveal no sites, and take
$b_{ai}=\sqrt m\,u_{ia}/N$ with $\|X_i\|\le1$. Zero is optimal
by sign symmetry. Its risk is
\[
 \sup_{\|X_i\|\le1}\left\|\frac1N\sum_i X_i u_i^\top\right\|_F^2
 =\sup_{\|T\|_F=1}\left(\frac1N\sum_i\|Tu_i\|\right)^2,
 \qquad T\in\mathbb R^{k\times m}.
\]
The averages converge uniformly in $T$ by compactness and the
Lipschitz bound. In the spherical limit, concavity of the square
root and permutation symmetry of the coordinates maximize the
average at $k$ equal squared singular values $1/k$. The projection
moments above therefore give $\mu_k^2/(k\mu_m^2)$.
The relaxation is the same supremum with unrestricted output
dimension, where $m$ dimensions suffice by singular value
decomposition. Its limit is $1/m$. This adapts the gap example of
Bri\"et, de Oliveira Filho and Vallentin~\cite[Section~6]{briet2010}.
Here the best weights and best unrestricted method coincide, so
the example only addresses the comparison with $V$.

\begin{corollary}[Distinct sampled sites]\label{cor:outcome-rank}
Suppose that every draw of positive probability observes distinct
sites. The independent-outcome lower bound improves to
$\gamma_k V/\gamma_{\max(k,2N)}$, with equality to $V$ once
$k\ge 2N$. More generally, take a maximizing pair $(M,d)$ and vectors
$h_j$ with $\|h_j\|^2=d_j-M_{jj}$, orthogonal between distinct slots
of any positive-probability draw. Then $2N$ can be replaced by
$\operatorname{rank}M+\dim\operatorname{span}\{h_j\}$.
This allows repeats of sites with zero variance at that pair.
\end{corollary}

\begin{proof}
Realize $M$ by vectors $u_j$ in a space orthogonal to all the $h_j$.
Use two copies $u_j\pm h_j$ at each site and give both half the
original target coefficient. Add independent uniform signs to the
draw, selecting the corresponding copy in each slot. For every
sign assignment the squared linear prediction error is
\[
 \Big\|\sum_l a_l u_{j(l)}-\sum_j b_j u_j\Big\|^2+
 \sum_l a_l^2(d_{j(l)}-M_{j(l)j(l)}).
\]
Its minimum is $\ell_\omega(M,d)$. Apply the finite-rank
exact-reading bound to this enlarged population and a method
ignoring the signs. Two copies of squared length $d_j$ define an
admissible equiprobable outcome law even after projection and
quantization. Their new means need not realize $M$.
For distinct sites, one noise direction per positive variance suffices.
\end{proof}

\paragraph{Finite real populations.}\label{par:scalar-rank}
At $k=1$ the worst-case factor is at most $\pi\gamma_r/2$,
where $r=N$ for exact readings and $r=2N$ for independent
outcomes at distinct sampled sites. In the latter case it suffices
to test a competitor at laws which at each site are deterministic
or fair signs of the prescribed magnitude. The lower bounds are
attained since the possible sign assignments are finite.
The classical Wallis ratio bound
\cite{kazarinoff1956,watson1959,chenqi2005}
gives $\gamma_r<r/(r+1/2)$, a strict improvement at every finite
population size. For a direct check, $\mu_r\mu_{r+1}=r$ implies
$\gamma_r(1+1/(2r))$ increases strictly in steps of two to one.
The scalar improvement for semidefinite rounding is already in
\cite[Theorem~2]{briet2010}. Here the comparison is against all
methods using the readings.

\begin{corollary}[Exact minimax weights]\label{cor:hilbert}
In Theorem~\ref{thm:balls}, replace $\mathbb R^k$ by any
infinite-dimensional real Hilbert space. In the outcome experiment
take Bochner-square-integrable readings. In both experiments scalar
weights are exactly minimax among all methods.
\end{corollary}

\begin{proof}
The upper bounds use Gram matrices of the site means and, for outcomes,
the sum of within-slot variances. Both identities hold in a real Hilbert
space. In the latter, off-diagonal cross moments are inner products of
the means by independence and Fubini.

Fix any competitor in an infinite-dimensional space. Restrict inputs
to an isometric copy of $\mathbb R^k$ and project its answer onto that
copy. Projection can only decrease squared loss. At every admissible
covariance, the proof of Theorem~\ref{thm:balls} forces risk at least
$\gamma_k$ times the average residual. For outcomes only finite
laws supported on spheres are needed, so the restricted experiment
requires no regularity of the competitor. Now $\gamma_k\to1$.

\end{proof}

\subsection{One sequence of designs for every dimension}\label{app:balls-sharp}

The dimension dependence admits a simple bound. The gamma recurrence
gives $\mu_k\mu_{k+1}=k$, while Cauchy--Schwarz gives
$\mu_k\le\sqrt{k}$. Applying the latter also in dimension $k+1$ yields
\begin{equation}\label{eq:balls-dimension}
 \frac{k}{\sqrt{k+1}}\le\mu_k\le\sqrt{k},\qquad
 1\le\frac1{\gamma_k}\le 1+\frac1k.
\end{equation}

\begin{proof}[Sharpness for exact readings in Theorems~\ref{thm:balls}
and~\ref{thm:complex}]
Return to the design of Section~\ref{sec:sharp}. Each of the $N=2^r$
vertices $u\in\{-1,1\}^r$ now carries a vector $X(u)$ of norm at most
one. We want its ordinary population mean $\bar X$. Pick a coordinate
$i$ uniformly and, independently, draw $m$ uniform vertices
$Z_1,\ldots,Z_m$ with replacement, where $1\le m\le N/2$. Write
$u^\pm$ for $u$ with coordinate $i$ set to $\pm1$. We observe the
whole face $u_i=-1$ and the values at $Z_1^+,\ldots,Z_m^+$.

\medskip\noindent\emph{Testing affine rules on a line.}
Fix a unit vector $v$ and restrict to $X(u)=a(u)v$ with $a(u)=\pm1$.
In each draw project the estimate $z+\sum_u W_uX(u)$ onto $v$,
combining coefficients of any repeated site. This gives scalar
weights $\langle v,W_uv\rangle$ and intercept $\langle v,z\rangle$.
Averaging the projected squared errors on $a$ and $-a$ gives the
squared error of the linear part plus $\langle v,z\rangle^2$.
Thus by~\eqref{eq:weights}, for every affine rule some such population
forces expected squared Euclidean error at least
\[
 L_{r,m}=\frac{(1-2m/N)^2}{(1+\sqrt r+2\sqrt m)^2}.
\]

\medskip\noindent\emph{Estimating a vector correction.}
Let $\bar X_i^-$ be the observed face mean. Both ends of each sampled
edge are observed, so we can average the half-differences
\[
 f_i(u)=\frac{X(u^+)-X(u^-)}2,\qquad
 \Delta_i=\frac1m\sum_{\ell=1}^m f_i(Z_\ell),\qquad
 e_i=\E_u f_i(u)=\E_u u_iX(u)=\bar X-\bar X_i^- .
\]
For $t\ge0$ set $\lambda=kt$. Use the estimate
$\bar X_i^-+S_\lambda(\Delta_i)$, where
$S_\lambda(d)=(1-\lambda/\norm d)_+ d$ for $d\ne0$ and
$S_\lambda(0)=0$. Whenever $\norm{d-e}\le\lambda$,
\[
 \norm{S_\lambda(d)-e}\le\min\{\norm e,2\lambda\}.
\]
Indeed the correction moves $d$ by at most $\lambda$. For the other
bound, if $\norm d>\lambda$ then
$\langle d,e\rangle\ge\norm d(\norm d-\lambda)$, hence
$\langle S_\lambda(d),e\rangle\ge\norm{S_\lambda(d)}^2$.
Expanding the square proves the claim. For $\norm d\le\lambda$
the correction vanishes.

Conditional on $i$, each component of $f_i$ lies in $[-1,1]$.
By Hoeffding's inequality and a union bound, except with probability
at most $2k\exp(-mt^2/2)$ all components of $\Delta_i-e_i$ are at
most $t$ in absolute value, so $\norm{\Delta_i-e_i}\le\sqrt{k}t\le\lambda$.
Even on the exceptional event the error has norm at most two.
Writing $c_i$ for the projection of $e_i$ onto the ball of radius
$2\lambda$ about zero, the expected squared error is at most
$\tau^2/r+8k\exp(-mt^2/2)$, where $\tau^2=\sum_i\norm{c_i}^2$.

\medskip\noindent\emph{Controlling the clipped effects.}
For $V(u)=\sum_i u_ic_i$ we have
\[
 \tau^2\le\sum_i\langle c_i,e_i\rangle
 =\E_u\langle V(u),X(u)\rangle\le\E_u\norm{V(u)} .
\]
Let $G$ be an independent standard Gaussian in $\mathbb R^k$,
$\alpha=\sqrt{2/\pi}$ and $H(g)=\sum_i\langle g,c_i\rangle^2$.
Project onto $G$ and apply Lemma~\ref{lem:signs} conditional on $G$.
Since $|\langle G,c_i\rangle|\le2\lambda\norm G$,
\[
 \alpha\,\E_u\norm{V(u)}
 =\E_G\E_u|\langle G,V(u)\rangle|
 \le\alpha\,\E_G\sqrt{H(G)}+2\lambda\mu_k .
\]
Rotational invariance gives
$\E[\langle G,v\rangle^2/\norm G]=\mu_k\norm v^2/k$
for every $v$. Indeed the expectations agree on an orthonormal basis
and sum to $\mu_k$. Take the ratio to be zero at the origin.
For $s=\mu_k/k$ we now obtain
\[
 2s\,\E\sqrt{H(G)}
 \le \E\frac{H(G)}{\norm G}+s^2\mu_k
 =s(\tau^2+\gamma_k).
\]
Combining these bounds gives $\tau^2\le\gamma_k+4\lambda\mu_k/\alpha$.
Thus the method has worst risk at most
\begin{equation}\label{eq:balls-risk}
 B_{k,r,m,t}=\frac{\gamma_k+4kt\mu_k/\alpha}{r}
               +8k\exp(-mt^2/2).
\end{equation}

Take $r=n^8$, $m=n^4$ and $t=1/n$. Then $rL_{r,m}\to1$ and
$rB_{k,r,m,t}\to\gamma_k$ for each fixed $k$. Hence every factor
below $1/\gamma_k$ fails for all sufficiently large $n$. With $k=2$
the unit ball is the complex unit disc and every complex multiplier
acts by a real matrix. This proves sharpness for complex means on
the same designs as for real means.
\end{proof}

\paragraph{Stability under perturbations.}
In each draw the method above is $3$-Lipschitz on arbitrary readings
in the maximum of the Euclidean distances at the observed sites.
Indeed the face mean and the average of the half-differences are each
$1$-Lipschitz. To see that $S_\lambda$ is $2$-Lipschitz, take
$\norm x\ge\norm y$. For $\norm y\le\lambda$ its outputs differ by
$(\norm x-\lambda)_+\le\norm{x-y}$. For $\norm y>\lambda$, adding
and subtracting $(1-\lambda/\norm x)y$ bounds the distance by
$\norm{x-y}+(\lambda/\norm x)(\norm x-\norm y)\le2\norm{x-y}$.

\begin{proof}[Sharpness for independent outcomes in Theorems~\ref{thm:balls}
and~\ref{thm:complex}]
The outcomes may be unbounded. Replace each vertex by $L=Nr^3$ sites.
Whenever the design visits that vertex we observe every site of
its block. Take any fixed positive number of independent readings per
selected site. If a vertex is revisited we reuse the first readings.
This is a design for the ordinary mean of all $NL$ site means.

For each block $u$ let $X(u)$ be the average of its site means and let
$Y(u)$ be the average of the first outcomes, imagining these also at
the unobserved sites. Independence and the unit second-moment bound give
\[
 \norm{X(u)}\le1,\qquad
 \E\norm{Y(u)-X(u)}^2\le1/L,\qquad
 \E\max_u\norm{Y(u)-X(u)}^2\le N/L.
\]
Run the preceding rule on $Y$. Compared with running it on $X$,
the root mean squared error increases by at most $3\sqrt{N/L}$
by the Lipschitz estimate and the triangle inequality in $L^2$.
Hence the worst risk is at most
$(\sqrt{B_{k,r,m,t}}+3r^{-3/2})^2$.
For the lower bound use deterministic outcomes constant throughout
each block. Any affine rule then reduces to one on the original
vertices by summing its matrices within each block. The lower
bound $L_{r,m}$ still applies. With the same parameters the scaled
bounds tend to $\gamma_k$ and $1$, respectively.
\end{proof}

Replication here transfers a lower bound on the price of linearity
between two experiments. Repeated measurements are also a classical
device for reducing noise in optimal recovery, for instance in
Plaskota's analysis of Gaussian observations
\cite[Theorem~3]{plaskota1996repeat}.

\subsection{A Fourier example with sampled coordinates}\label{app:fourier}

Here the readings are exact and the target changes with the draw.
Take $N=4^r$ sites indexed by
$u\in\{1,i,-1,-i\}^r$ with $|x(u)|\le1$. Independently select a
uniform $j\in\{1,\ldots,r\}$ and $m=\lceil\sqrt r\,\rceil$ independent
uniform sites, with replacement. We want
$e_j=N^{-1}\sum_u x(u)\overline{u_j}$.

For a linear rule with worst risk $F$, combine repeated weights at
each distinct observed site into $w_u$ and put $S=\sum_u w_u u_j$.
Testing the $r$ populations $x(u)=u_h$ in turn and retaining only the
draws with $j=h$ gives $\|1-S\|_{L^2}\le\sqrt{rF}$, with $L^2$
over draws. Write $A$ for the observed set. Next test independent fair signs
$x(u)$. The mean squared discrepancy of a linear form is the sum of
squared moduli of its coefficients. Thus
\[
 \E\sum_{u\in A}|w_u-\overline{u_j}/N|^2\le F,\qquad
 \|S-|A|/N\|_{L^2}\le\sqrt{mF}.
\]
The second bound uses Cauchy--Schwarz on at most $m$ terms.
The triangle inequality gives
\[
 1-m/N\le\|1-|A|/N\|_{L^2}\le(\sqrt r+\sqrt m)\sqrt F,
 \qquad
 rF\ge\frac{(1-m/N)^2}{(1+\sqrt{m/r})^2}.
\]

For the upper bound take the sample average $D_j$ of
$x(u)\overline{u_j}$, and use $S_t(D_j)$ for $t=r^{-1/8}$.
Hoeffding's inequality on the two components gives
$\Pr(|D_j-e_j|>t)\le4\exp(-mt^2/4)$. As before, project $e_j$ to
$c_j$ of modulus at most $2t$ and put $\tau^2=\sum_j|c_j|^2$.
The risk is at most $\tau^2/r+16\exp(-mt^2/4)$ and
\[
 \tau^2\le\operatorname{Re}\sum_j\overline{c_j}e_j
              \le\E_u\Big|\sum_jc_j u_j\Big|.
\]
Each $u_j$ has the law of
$e^{-i\pi/4}(\varepsilon_j+i\varepsilon'_j)/\sqrt2$
for two independent fair signs. The last sum therefore has $2r$
independent signs with planar coefficient vectors of total squared
length $\tau^2$ and maximum length at most $2t$. The Gaussian
projection argument of Appendix~\ref{app:balls-sharp} with $k=2$
and $\lambda=t$ gives $\tau^2\le\pi/4+4t\mu_2/\alpha$.
The scaled upper bound tends to $\pi/4$ and the scaled lower bound
to $1$, which proves the second sharpness claim.

\section{The examples in full, and further remarks}\label{app:more}

\paragraph{Weighted means for three pairs.} Let $m_1,m_2,m_3$ be the mean scores of the three topics, let $\bar m$ be their mean, and let $T$ be the mean of their squares. For each topic take the average of its $k$ outcomes. It lies between $-1$ and $1$ and has the mean $m_s$, so its variance is at most $1-m_s^2$. The three averages are independent. So $c$ times the average of all outcomes has an error of at most
\[(1-c)^2\,\bar m^2+\tfrac{c^2}3(1-T)\ \le\ (1-c)^2\,T+\tfrac{c^2}3(1-T).\]
For $c=1$ this is at most $\frac13$. For $c=\sqrt3/(1+\sqrt3)$ we have $c^2/3=(1-c)^2$, so it is $(1-c)^2\approx0.1340$.

No weighted mean does better. Let $F$ be the worst error of some weights, and let $S$ be the sum of all weights in a draw. If all scores are $1$, then the estimate is $S$ and should be $1$. If every topic has the scores $1$ and $-1$ in random order, then the estimate should be $0$. Its mean square is the sum of the squares of three sums of weights, one for each topic. This is at least $S^2/3$ by the Cauchy--Schwarz inequality. So the root mean squares of $1-S$ and of $S$ are at most $\sqrt F$ and $\sqrt{3F}$. They add up to at least $1$, so $F\ge1/(1+\sqrt3)^2$.

\paragraph{Unrestricted estimation for three pairs.} Suppose that the scores of the picked questions are seen. A topic is good if both scores are $1$, bad if both are $-1$, and mixed if they are $1$ and $-1$. The table gives the errors to three decimals.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
mean squared error for scores $1$ and $-1$ & average & $0.634\,\times$ average & better method\\
\midrule
three good topics & $0$ & $0.134$ & $0.125$\\
two good, one mixed & $0.111$ & $0.104$ & $0.125$\\
one good, two mixed & $0.222$ & $0.104$ & $0.101$\\
three mixed & $0.333$ & $0.134$ & $0.125$\\
two good, one bad & $0$ & $0.015$ & $0.028$\\
one good, one bad, one mixed & $0.111$ & $0.045$ & $0.028$\\
\bottomrule
\end{tabular}
\end{center}
If good and bad are exchanged, the errors stay the same. Scores between $-1$ and $1$ are never worse, because all three errors are convex functions of each single score. No method has a smaller worst error than the last one. To see this, let the six scores be random, with $q=\frac12-1/\sqrt{17}\approx0.257$. With chance $1-3q$ all six are equal. With chance $q$ two topics have four equal scores and the third topic is mixed. With chance $2q$ all three topics are mixed. Within each kind all cases are equally likely. By symmetry it suffices to condition on three positive observations
or on two positive and one specified negative observation.
The posterior means of the target in these two cases are
\[
 \frac{(1-3q)/2+q/6}{(1-3q)/2+q/4+q/4}=\frac{8-\sqrt{17}}{6},
 \qquad
 \frac{(2/3)q/12}{q/12+q/4}=\frac16.
\]
Thus the linear-plus-cubic rule in the introduction is Bayes.
On each of the three types receiving mass its risk equals
$(21-4\sqrt{17})/36$. This proves the matching lower bound.
The same scores show that no method gets below this value for any $k$, because the outcomes do not tell more than the scores.

\paragraph{Many topics.} For $n$ topics the best weights have the worst error $1/(1+\sqrt n)^2$, by the same proof. If the scores of the picked questions are seen, best methods are known \cite[Theorem~1]{hull2026}, \cite[Theorems~2.1 to~2.3]{sudijono2026}. We estimated the ratio for $n=3,10,20,33,34,35,50$.
The largest numerical value among these seven was $1.171$, for $n=34$.
This is a floating-point comparison on the specified list.

\paragraph{How many sites should we visit?}
Let $N\ge2$, $1\le m\le N$ and $k\ge1$ be integers.
A site $j$ has a response law with mean $x_j$ and second moment
at most one. We want $\bar x=N^{-1}\sum_j x_j$.
Before any readings, a known plan draws a list of
sites from finitely many possibilities. Its law is independent
of all unknowns. Conditional on the list, all readings are independent,
including those from the same site. Let $R$ count the distinct
sites and $L$ count all readings.

\begin{theorem}[Two sampling budgets]\label{thm:repeat-srs}
Among plans with $\E R\le m$ and $\E L\le mk$, and all estimators,
the least worst mean squared error is
\[
 \left(\frac{\sigma}{1+\sigma}\right)^2,\qquad
 \sigma^2=\max\{\alpha,\beta\},\qquad
 \alpha=\frac{N-m}{m(N-1)},\qquad \beta=\frac1{mk}.
\]
Choose $m$ sites uniformly without replacement, take $k$ readings
per site and divide their grand average $T$ by $1+\sigma$.
This plan and rule attain the bound. The value is unchanged if
the readings must be signs. With exact data $|x_j|\le1$ and only
the first budget, the same conclusion holds with $\beta=0$.
\end{theorem}

\begin{proof}
Write $q=N^{-1}\sum_j x_j^2$ and $w$ for the average response
variance across sites. The proposed $T$ is unbiased and
\[
 \operatorname{Var}T=\alpha(q-\bar x^2)+\beta w,
 \qquad w\le1-q.
\]
Indeed the means at two distinct positions of a uniform sample
have covariance
$-(q-\bar x^2)/(N-1)$. Averaging the conditional variance of
the readings supplies $\beta w$. This is the classical separation
of sampling and response variance
\cite{hansen1961}, \cite[Theorems~2.2 and~11.1, \S13.10]{cochran1977}.
The calculation works for any fixed-size design giving the same
first two moments of the sample mean for every population.
In particular, constant first-order and constant pair inclusion probabilities
suffice. With $c=1/(1+\sigma)$,
\[
 \E(cT-\bar x)^2\le(1-c)^2\bar x^2+
                  c^2\sigma^2(1-\bar x^2)
             =\left(\frac{\sigma}{1+\sigma}\right)^2 .
\]
For exact data take $w=0$ and $T$ the sample mean.

For the converse, consider a random sign mean $\theta$ with
$(1+\theta)/2\sim\mathrm{Beta}(s/2,s/2)$, $s>0$.
Given $\theta$, take $n$ independent signs with this mean and sum
$S_n$. The prior variance of $\theta$ is $1/(1+s)$ and its
posterior mean is $S_n/(n+s)$. Since
$\E S_n^2=n+n(n-1)/(1+s)$, the mean posterior variance is
\[
 B_s(n)=\frac{s}{(1+s)(n+s)} .
\]
These identities also hold for $n=0$.

First give every site the same sign law of mean $\theta$.
Conditional on the list the Bayes risk is $B_s(L)$.
For a related posterior-variance calculation with failed contacts
see \cite[Proposition~3.1]{tao2026}.
Convexity and monotonicity give $\E B_s(L)\ge B_s(mk)$.
Setting $s=\sqrt{mk}$ gives the claimed bound when
$\beta\ge\alpha$. This uses the classical binomial minimax rule
of Hodges and Lehmann~\cite[Section~5]{hodges1950}.
Wald~\cite[p.~142, note~11]{wald1950} credits an earlier
discovery to H.~Rubin.

Next assign each site one fixed sign, independently given
$\theta$, and return that sign on every visit.
This is the finite-population problem of Hodges and
Lehmann~\cite{hodges1982}. For fixed sample size see also
Rinott~\cite{rinott2009} and the account in
\cite[pp.~4--5]{sudijono2026}. For the hypergeometric model,
see \cite{hodges1950,trybula1958}. We use the beta mixture
in \cite[Chapter~5, Example~1.17, (1.43)--(1.45)]{lehmann1998}.
For a related quota calculation with separate arms
see the study of scarce treatment quotas~\cite{csdesign}.
Given the list, only its $r=R$ distinct signs are informative.
The $N-r$ unseen signs contribute conditional variance and
uncertainty in their common mean. The resulting Bayes risk is
\[
 H_s(r)=\frac{(N-r)\E(1-\theta^2)+(N-r)^2 B_s(r)}{N^2}
       =\frac{s(N+s)}{N^2(1+s)}\,\frac{N-r}{r+s}.
\]
Again $\E H_s(R)\ge H_s(m)$ by convexity and monotonicity.

Put $c_0=1/(1+\sqrt\alpha)$. When $m<N-1$, choose
$s=m(1-c_0)/(c_0-m/N)>0$.
Indeed $(N-m)(N-1)>m$ gives $c_0>m/N$.
At $r=m$ the posterior mean of the population is
\[
  \frac{S_m}N+\frac{N-m}N\frac{S_m}{m+s}
   =c_0\frac{S_m}{m}.
\]
For a uniform sample this rule has risk $(1-c_0)^2$ on every
fixed sign population, by the variance calculation with $q=1$.
Hence $H_s(m)=(1-c_0)^2$.
When $m=N-1$, independent fair site signs give Bayes risk
$\E(N-R)/N^2\ge1/N^2=(1-c_0)^2$.
At $m=N$ the exact-data bound is zero.
The two lower bounds apply to every admissible plan, so the
larger one completes the proof.
\end{proof}

\paragraph{Comparison with related design problems.}
The two budgets permit a different allocation on each draw.
The proof uses their expectations by keeping each prior fixed
as the list length varies. The choice matters. For prescribed
random sample sizes, applying a fixed-size minimax rule separately
at each size can lose optimality, both for multinomial observations
\cite[Section~2]{he1990} and for sampling without replacement
\cite{amrhein1995,he1995domain}.
Aggarwal~\cite{aggarwal1959} includes the cost of sampling in the loss.
Here the two costs are constrained separately in expectation.
Aronow and Lopatto~\cite[Theorem~3]{aronow2026} optimize under
an expected size constraint with design-unbiased estimation.
In a treatment experiment, assigning one of two treatments
reveals just one of a site's two potential outcomes. Hull
\cite[Theorem~1]{hull2026} and Sudijono, Dobriban and Tchetgen
Tchetgen~\cite[Theorems~2.2 and~5.1]{sudijono2026} study the
corresponding minimax designs. For model evaluation, Cheng et al.~\cite[Theorems~3--4]{cheng2026}
study confidence intervals under a coverage and repetition budget,
Fitas
\cite[Theorem~1]{fitas2026} imposes position balance across
answer orders, and Xiao~\cite[Theorems~1--2]{xiao2026} studies
two-stage allocation when preliminary responses can guide
further sampling.

For the $1{,}000$ questions in Section~\ref{sec:model}, $m=100$ and $k\ge2$ give
$\sigma^2=\alpha=1/111$. Repeats beyond the second leave the
worst risk unchanged. With $m=400$ and $k=1$,
$\sigma^2=\beta=1/400$. On the percentage scale the worst root
mean squared errors of the plain and shrunken averages are
$50\sigma$ and $50\sigma/(1+\sigma)$ points. For the plain
average the bound is attained by a population split evenly
between signs in the first example and by identical fair coins
in the second.

\paragraph{The program finds $V$.}
Write $\delta(M)$ for the diagonal of $M$. First omit coordinates $j$
with $d_j=0$ throughout $D$. Their values and outcomes vanish almost
surely, and a positive semidefinite matrix with $M_{jj}=0$ has zero
row and column $j$. For each remaining $j$, choose a list in $D$ with
$d_j>0$. Their average is positive in every remaining coordinate.
If none remain, both values below are zero.

Fix real weights $w$ and use $v$ from Section~\ref{sec:compute}. Set
$n_j=0$ in case~(a) and $n_j=\E\sum_{\ell:j_\ell=j}w_\ell^2$ in
case~(b). For $M\succeq0$ and $d\in D$ put
\[
 C_w(M,d)=\E\,v\T Mv+n\cdot\bigl(d-\delta(M)\bigr).
\]
Call a pair feasible when $\delta(M)=d$ in case~(a) and
$\delta(M)\le d$ in case~(b). A certificate for $w$ is a list
$\lambda\ge n$ satisfying~\eqref{eq:guarantee}. The unit-box covariance
relaxation appears in \cite[Section~2.1, equation~(2)]{chen2020}.

\begin{theorem}[Diagonal certificates]\label{thm:certificate}
For each $w$ there are a feasible pair $(M_*,d_*)$ and a certificate
$\lambda$ such that for every feasible $(M,d)$ and every certificate
$\mu$ for $w$,
\[
 C_w(M,d)\le \lambda\cdot d\le\lambda\cdot d_*
 = C_w(M_*,d_*)\le\mu\cdot d_* .
\]
One can choose $w$ so that the common value is $V$ and the last
inequality holds for every certificate of \emph{any} weights.
In case~(b), $V$ denotes the value in Appendix~\ref{app:noise}.
\end{theorem}

\begin{proof}
Write $G(M)=\E\,v\T Mv$. Summing~\eqref{eq:guarantee} over a
decomposition of $M$ into rank-one matrices gives
$G(M)\le\lambda\cdot\delta(M)$. Thus $C_w(M,d)\le\lambda\cdot d$.
Taking $M=xx\T$ gives the actual error in case~(a) and an upper bound
in case~(b) by Appendix~\ref{app:noise}. The largest covariance payoff
$B$ exists by compactness. In case~(a)
allowing $\delta(M)\le d$ gives the same maximum, since adding the
unused diagonal to $M$ can only increase $G$.

We use the separation argument for Slater duality
\cite[Section~5.3.2]{boyd2004certificate}. The open convex set of
$(u,t)$ satisfying
\[
 u>\delta(M)+s-d,\qquad t<G(M)+n\cdot s
 \quad\text{for some }M\succeq0,\ s\ge0,\ d\in D
\]
excludes $(0,B)$. Here $>$ is strict in every coordinate. Indeed $u=0$ forces $s\le d-\delta(M)$.
It contains $(0,-1)$ by the positive list above. By hyperplane separation, some linear functional is
strictly smaller on this set than at $(0,B)$. Its coefficient on $t$
is positive, since $B\ge0$. Normalize it to $t-\lambda\cdot u$. Taking limits gives
\[
 G(M)+n\cdot s\le B+\lambda\cdot\bigl(\delta(M)+s-d\bigr).
\]
Taking $M=0$ and $s=0$ yields $\lambda\cdot d\le B$ throughout $D$.
At a maximizing pair use $M=M_*+H$ and
$s=d_*-\delta(M_*)+h$, with $H\succeq0$ and $h\ge0$. Subtraction gives
$G(H)+n\cdot h\le\lambda\cdot(\delta(H)+h)$.
Testing unit vectors for $h$ and rank-one matrices for $H$ proves
both certificate conditions. The first bound in the proof now gives
the stated equalities.

Finally Theorem~\ref{thm:weights}, applied in case~(b) to the extended
covariance of Appendix~\ref{app:noise}, gives weights and a pair
$(M_*,d_*)$ with $C_w(M,d)\le V\le C_{w'}(M_*,d_*)$ for every
feasible pair and every $w'$. This pair is maximizing for $w$, and
any certificate for $w'$ costs at least $V$ on $d_*$.
\end{proof}

\paragraph{Known algorithms.} If there are too many draws to list them, one can sample the draws \cite[Algorithm~2]{chen2020} or use gradient steps \cite{browncohen2021}. Algorithm~1 in \cite{chen2020} takes a best linear prediction for a hardest matrix $M_0$. If $M_0$ is singular, there can be several, and some of them are bad for other matrices. Take two numbers between $-1$ and $1$. With chance $\frac1{10}$ nothing is seen, and $(x_1+x_2)/2$ is wanted. Otherwise both are seen, and $x_1$ is wanted. The hardest matrix has all entries $1$, as if both numbers were always equal. So the estimate $(x_1+x_2)/2$ in the second case is perfect for $M_0$, and the pseudoinverse that they propose for singular matrices chooses it. But at $x=(1,-1)$ its error is $0.9$. The estimate $x_1$ in the second case has the worst error $0.1$.

\paragraph{Other knowledge.} Here is a set $K$ for which weighted means are bad. Of $H^4$ numbers, $H^2$ are seen, chosen at random, and the mean is wanted. Each number is the sum of a regular part between $-H$ and $H$ and an extra part, and the sizes of all extra parts add up to at most $H^4$. One method cuts the numbers seen off at $\pm H$ and takes their average. Cutting all numbers changes their mean by at most $1$, and the average of $H^2$ random numbers between $\pm H$ has a variance of at most $1$. So its worst error is at most $2$. Now let $F$ be the worst error of some weights, and let $S$ be their sum in a draw. If all numbers are $H$, the root mean square of $H(S-1)$ is at most $\sqrt F$. If one random number is $H^4$ and all others are $0$, the mean is $1$. So the root mean square of the estimate is at most $\sqrt F+1$. It is at least that of $HS$, because the squared weights add up to at least $S^2/H^2$. Together this gives $H\le2\sqrt F+1$, or $F\ge(H-1)^2/4$. For $H=11$ this is $25$ against $2$.

\paragraph{Changes of the design in Section~\ref{sec:sharp}.} No smaller factor is enough even if only a tiny share of the questions is seen. Let the draw show only $r^2$ random questions without the feature, and let the method use their average. This adds at most $1/r$ to the root of the error, which is small against $1/\sqrt r$, and the chance of $|\Delta-e_i|>t$ is still at most $4e^{-mt^2/2}$. The same is true if every question has the same chance of being picked. Let a coin decide from which half only $m$ questions are drawn. The proof stays the same, up to signs.

\section{Formal scope}\label{app:lean}

The standalone Lean~4 package covers the exact three-pair minimax
values and separation (Section~\ref{sec:intro},
Appendix~\ref{app:more}), the real comparison, covariance floor and
minimax matching (Theorems~\ref{thm:main}, \ref{thm:floor}
and~\ref{thm:weights}), real ordinary-mean, affine and second-moment
sharpness plus the conditional finite clipped comparisons
(Theorem~\ref{thm:sharp}, Appendix~\ref{app:sharp}), real vector
targets and shifted centers (Theorem~\ref{thm:vector}), complex
Hermitian comparisons and both complex sharpness constructions
(Theorem~\ref{thm:complex}, Appendix~\ref{app:fourier}),
dimension-independent Euclidean comparisons, sharpness and dimension
bounds (Theorem~\ref{thm:balls}, Appendix~\ref{app:balls-sharp}),
the two expected-budget sampling results
(Theorem~\ref{thm:repeat-srs}), and diagonal certificates and
saddle-point programs (Section~\ref{sec:compute},
Theorem~\ref{thm:certificate}). We make the quantifiers explicit.

\paragraph{A witness and a bound.}
In both parts of Theorem~\ref{thm:main} the weights are fixed
before the competing method is chosen. For each competitor a single
population or tuple of laws witnesses the bound against every
admissible input to the weighted mean. For complex or vector observations,
a bound on a competitor over finite-support tests implies a bound
on each risk of the chosen weights. These statements require
neither a measurable choice of worst case nor attainment of a
worst case. The Euclidean comparison chooses the weights before
the dimension. The sharpness constructions choose a sequence
before fixing that dimension. How far one must go in the sequence
can depend on the dimension.

\paragraph{Scope of the calculations.}
The finite proofs of the three-pair values concern observing the
selected scores exactly. The transformer-checkpoint realization and
benchmark corollary (Section~\ref{sec:model},
Corollary~\ref{cor:model}) and the finite-rank and
infinite-dimensional Hilbert corollaries
(Corollaries~\ref{cor:draw-rank}--\ref{cor:hilbert}) are presented
as mathematical arguments in the text rather than included in the
standalone Lean package. Randomization reductions, translation in
the complex case, the plane interpretation of the lower examples and
detailed numerical tables are likewise written arguments. For
Theorem~\ref{thm:certificate}, the formal statements assume a
coordinatewise positive vector in $D$, after omitting identically
zero coordinates as in the text. The proofs of the asymptotic
constants are independent of the numerical tables and finite
comparisons. For the finite clipped comparisons in
Appendix~\ref{app:sharp}, Lean takes the first-level estimate
proved there as a hypothesis. At $r=2500$ it also assumes the
excess bound obtained by rounding and the separate integer calculation. For independent outcomes the formal comparison tests the competitor
on laws of finite support. The text treats infinite risk separately.

We use Mathlib's probability and analysis libraries~\cite{mathlib}.
The Gaussian length calculation adapts the chi-mean recurrence
proved by Kei Tsukamoto in StatsMLlib~\cite{StatsMLlib}.

For Theorem~\ref{thm:repeat-srs}, Lean checks the two upper
bounds and matching lower bounds over arbitrary preassigned lists
subject to the expected budgets. Its lower-bound proof follows
the differential comparison of Hodges and Lehmann
\cite[\S2, Problem~5, (2.10)]{hodges1951}. Under independent signs
of mean $x$, the response $g(x)=\E_x f$ to any statistic of
$n$ signs satisfies $(1-x^2)g'(x)=\E_x[(S_n-nx)f]$.
For $a,b\ge0$, the expression
$a(1-x^2)g'(x)-bxg(x)$ is nonnegative somewhere on $[-1,1]$.
Check the endpoints and, if $g(-1)<0<g(1)$, the first zero.
The formal proof applies this test after averaging the score over
the random list and uses a supporting line in its sample size.
It proves the risk inequalities without formalizing the beta
posterior identities used in the text.

\end{document}